%% file: carriers.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Where the second moment of a character sum lies},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\e}{\mathrm e}
\newcommand{\Pp}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cI}{\mathcal I}
\newcommand{\cX}{\mathcal X}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\mass}{\mathfrak m}
\newcommand{\ds}{\mathrm d}
\newcommand{\dt}{\,\frac{\mathrm dt}{2\pi}}
\newcommand{\Hi}{\mathfrak H}
\newcommand{\Law}{\operatorname{Law}}
\makeatletter
\renewcommand*\l@section{\vskip3pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Where the second moment\\[3pt]
of a character sum lies\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $q$ be prime and $Y=\min(M,q/M)\to\infty$.
For $B=\sum_{n\le M}\chi(n)$, choose a nonprincipal
character modulo $q$ with probability proportional to $|B|^2$.
Then $\log(|B|^2/M)/\sqrt{2\log\log Y}$ converges to the
absolute value of a standard normal random variable.
In particular, for fixed real $v$ the ordinary mean of
$(|B|^2/M)^{1+v/\sqrt{2\log\log Y}}$ tends to
$2\exp(v^2/2)\Phi(v)$, where $\Phi$ is the standard normal
distribution function. The result holds at either parity.
At the square-root length a term from nonzero determinants
can be written using the same Euler product at two opposite
frequencies.

We give a joint transition for multiplicative weights, short
intervals and additive phases tending to frequency zero.
A Brownian maximum with drift describes both the logarithmic
sizes and the fraction of the second moment carried by events of
vanishing probability. For Steinhaus random multiplicative
functions and for sufficiently short character sums, the
remaining fraction is the variance of a complex Gaussian
limit. In unweighted Steinhaus intervals this variance was
determined by Harper, Soundararajan and Xu. We use barriers
in the manner of Harper and evaluate all fixed moments below
the transition by integrating over matrices of prime factors.

For a fixed squarefree polynomial, a bias of either the
Liouville or the M\"obius function forces large character
sums on quotients of its values. A single prescribed additive
phase suffices for a positive proportion of the characters
at every prime modulus in the stated range.
\end{abstract}
\tableofcontents
\clearpage
\input{statements}
\input{rough}
\input{cutoffs}
\input{barriers}
\input{separation}
\input{matrices}
\input{laws}
\input{determinants}
\input{central}
\input{completion}
\input{quotients}
\input{references}
\end{document}

%% file: statements.tex
\section{How many characters carry half the mean square?}\label{sec:statements}

For a prime $q$, let $\cX$ consist of the nonprincipal
Dirichlet characters modulo $q$, optionally restricted to
one of the two parities. Write $N_q=|\cX|$ and put
\[
                        B(\chi)=\sum_{n\le M}\chi(n).
\]
How small a subset of $\cX$ can account for half of
$\sum_{\chi\in\cX}|B(\chi)|^2$? An ordinary mean below gives
each character in $\cX$ probability $1/N_q$.

\begin{thm}\label{th:opening}
Assume $Y=\min(M,q/M)\to\infty$. Put $s_Y=\sqrt{2\log\log Y}$
and let $\Phi$ be the standard normal distribution function.
The least possible cardinality of such a set is
\begin{equation}\label{eq:opening}
         N_q\exp\left(-\Phi^{-1}(3/4)s_Y+o(s_Y)\right).
\end{equation}
For each $x\ge0$ one has
\begin{equation}\label{eq:openingdist}
  \frac1{N_q M}
    \sum_{\substack{\chi\in\cX\\ |B(\chi)|^2\le M\exp(x s_Y)}}
             |B(\chi)|^2\ \longrightarrow\ 2\Phi(x)-1 .
\end{equation}
For every fixed real $v$,
\begin{equation}\label{eq:openingmom}
   \frac1{N_q}\sum_{\chi\in\cX}
      \left(\frac{|B(\chi)|^2}{M}\right)^{1+v/s_Y}
                    \ \longrightarrow\ 2\e^{v^2/2}\Phi(v).
\end{equation}
These statements also hold for $B(\chi)=\sum_{M<n\le2M}\chi(n)$.
\end{thm}

For instance, $\Phi^{-1}(3/4)=0.67448\ldots$ in
\eqref{eq:opening}. The principal character could affect
\eqref{eq:openingmom} for long sums and $v>0$.

We give a more general statement. It allows one to move
mass back to ordinary values by multiplying the summands
by a slowly oscillating phase. It also shows how the law
changes when the mean square of the coefficients at primes
passes through one.

\subsection{The sums}

Put $L=\log M$, $\ell=\log L$. Let $b=b_M$ be a multiplicative
function with $b(1)=1$ and put $r(n)=|b(n)|^2$. We assume
that for fixed $C,c>0$ and all $x\ge2$,
\begin{equation}\label{eq:primes}
 |b(p^j)|\le C(j+1)^C\quad(j\ge1),\qquad
 \sum_{p\le x} r(p)\log p
     =\kappa x+O\left(x\exp(-c\sqrt{\log x})\right).
\end{equation}
Here and below $p$ denotes a prime. We allow $\kappa$ to vary
in a fixed compact subset of $(0,\infty)$, with uniform
constants in \eqref{eq:primes}. Examples are the coefficients
of $\zeta(s)^\beta$ for positive $\beta$ in a compact interval,
with $\kappa=\beta^2$, and the square roots of root counts used
in Section~\ref{sec:quotients}.

Let $1\le A\le L^{C_0}$ for some fixed $C_0$. The weight
$w=w_M$ is supported in $[L^{-C_1},L^{C_1}]$
and satisfies $\int_0^\infty|w(u)|^2\dd u=1$.
Its supremum and total variation are at most $L^{C_1}$, with
$C_1$ fixed. We use its Mellin transform on the critical line,
\[
 W(t)=\int_0^\infty w(u)u^{1/2+it}\frac{\dd u}u,\qquad
    \int_{\R}|W(t)|^2\dt=1.
\]
We require the following three bounds, uniformly in $M$,
for $T\ge A$ and $v\in\R$, with fixed $\xi>0$,
\begin{align}
  \sup_t |W(t)| &\ll A^{-1/2},&
       \int_{|t|>T}|W(t)|^2\dt &\ll (A/T)^\xi, \label{eq:flat}\\
 \left|\int_{\R}|W(t)|^2\e^{itv}\dt\right|
                                  &\ll (1+A|v|)^{-1}. \label{eq:decor}
\end{align}

Two examples with a fixed, piecewise smooth, compactly supported
function $w_0$ of norm one are
\begin{equation}\label{eq:weights}
  w(u)=w_0(u)\e^{iau},\quad A=1+|a|,\qquad
  w(u)=\sqrt A\,w_0(A(u-u_0)),\quad u_0>0 .
\end{equation}
In both examples assume that the supports of $w$ stay in
a fixed compact subset of $(0,\infty)$. We can use $\xi=1$.
Thus one can take the indicator of $(1,2]$ in the first
example and that of $(0,1]$ in the second.
For the first example, the second derivative test in
$\log u$ gives the supremum in \eqref{eq:flat} when $|a|\ge1$.
For $|t|$ larger than a sufficiently large multiple of $A$,
one integration by parts on each smooth piece gives $O(1/|t|)$.
In \eqref{eq:decor}, Plancherel gives a correlation between
two arguments of $w$ in ratio $\exp(v)$. The support bounds
$|v|$ and the phase is linear with frequency of absolute
value $|a||1-\exp(v)|$. This proves \eqref{eq:decor} by
integration by parts. For the second example one has
$|W(t)|\ll\min(A^{-1/2},\sqrt A/|t|)$ and the correlation
vanishes for $|v|>C/A$.

\subsect{Three choices of averaging}
We study
\begin{equation}\label{eq:sum}
  B=\sum_n b(n)w(n/M)X(n),\qquad
      D=\E |B|^2,\qquad U=|B|^2/D,\qquad
                  \dd\Pp_* = U\dd\Pp .
\end{equation}
In the independent model $X$ is completely multiplicative
and the $X(p)$ are independent and uniform on the unit circle.
We call this the Steinhaus model. The two arithmetic models
are as follows.
\begin{enumerate}
\item Choose a uniform character $\chi$ modulo a prime $q$
and put $X(n)=\chi(n)$. Set $\Hi=q$.
\item Put $X(n)=\chi(n)n^{i\theta}$, where $\theta$ is uniform
on any interval of length $H\ge1$ and independent of $\chi$.
Here $q$ is a prime at least $M^\eta$ for a fixed $\eta>0$,
or $q=1$ and $\chi(n)=1$ throughout. Set $\Hi=qH$.
\end{enumerate}
For arithmetic models we assume, with any fixed $K>0$,
\begin{equation}\label{eq:height}
                     \Hi\ge M^{2+\ell^{-K}}.
\end{equation}
This includes every fixed positive power margin in the exponent.
For Steinhaus take $\Hi=+\infty$. In all three models
\begin{equation}\label{eq:D}
 D\sim c_b M L^{\kappa-1},\qquad
 c_b=\frac1{\Gamma(\kappa)}
       \prod_p (1-p^{-1})^\kappa
                   \left(1+\sum_{j\ge1}\frac{r(p^j)}{p^j}\right)
                    \asymp 1 .
\end{equation}
The product is taken in order of increasing primes.

\subsection{The transition}

For a real $x$ put $x_+=\max(x,0)$. Write
\begin{equation}\label{eq:scales}
 s=\sqrt{2\kappa\ell},\qquad m=(\kappa-1)_+\ell,\qquad
                   h_0=(m-\log A)_+ .
\end{equation}
Suppose that
\begin{equation}\label{eq:limits}
   \frac{(\kappa-1)\ell}{s}\longrightarrow\gamma
                            \in\R\cup\{+\infty\},\qquad
   \frac{\log A-m}{s}\longrightarrow a_*
                            \in[-\infty,+\infty].
\end{equation}
In particular $\gamma=0$ for fixed $\kappa=1$, and
$\gamma=+\infty$ for fixed $\kappa>1$.
Let $\cB$ be standard real Brownian motion and $Z$ a
standard real normal variable. Define
\begin{equation}\label{eq:maximum}
 V_\gamma=\begin{cases}
     \displaystyle\max_{0\le u\le1}(\cB(u)+\gamma u)-\gamma_+
                                                   &(\gamma\in\R),\\
     Z &(\gamma=+\infty).
 \end{cases}
\end{equation}
Write $F_\gamma$ for its distribution function. For finite
$\gamma$ and $x=z+\gamma_+\ge0$ the reflection formula gives
\[
  F_\gamma(z)=\Phi(x-\gamma)-\e^{2\gamma x}\Phi(-x-\gamma).
\]
Indeed, under drift $\gamma$ the endpoint density of paths
staying below $x$ is the difference of the two reflected
normal densities for zero drift multiplied by
$\exp(\gamma\cB(1)-\gamma^2/2)$ at the endpoint.
For $x<0$ the probability is zero.
In particular $V_0$ has the law of $|Z|$.

\begin{thm}\label{th:law}
Under $\Pp_*$,
\begin{equation}\label{eq:biased}
    Y=\frac{\log U-h_0}{s}\quad\Longrightarrow\quad
    Y_\infty=
       \begin{cases}
       V_\gamma & (a_*=-\infty),\\
       (V_\gamma-a_*)_+-(-a_*)_+ &(a_*\in\R),\\
       0 & (a_*=+\infty).
       \end{cases}
\end{equation}
The value of $Y$ on $B=0$ is immaterial. For every fixed
$v\in\R$ the ordinary moments satisfy
\begin{equation}\label{eq:moments}
       \e^{-v h_0/s}\E U^{1+v/s}
                   \ \longrightarrow\ \E \exp(vY_\infty).
\end{equation}
The assertions hold for every sequence satisfying the hypotheses,
including arbitrary starting points of the intervals in $\theta$.
\end{thm}

Thus for finite $a_*$, the variable $\log U/s$ under $\Pp_*$
has limiting mass $F_\gamma(a_*)$ at zero. The next theorem
describes this part of the mean square under the original
sampling rule. Write $F=F_\gamma(a_*)$ with the usual conventions
at infinity.

\begin{thm}\label{th:mass}
For $0<\alpha<1$ put
\[
 p_M(\alpha)=\inf\{\Pp(E): \E U\ind_E\ge\alpha\}.
\]
In each of the models the following assertions hold.
\begin{enumerate}
\item If $\alpha<1-F$, then
\begin{equation}\label{eq:p}
 \log p_M(\alpha)=\log A-m-sF_\gamma^{-1}(1-\alpha)+o(s).
\end{equation}
\item At $\alpha=1-F$ with $0<F<1$ one has
$p_M(\alpha)\to0$ and $\log p_M(\alpha)=o(s)$.
\item If $\alpha>1-F$, then $\liminf p_M(\alpha)>0$.
\end{enumerate}
If in addition $\log\Hi/\log M\to+\infty$, then under $\Pp$
\begin{equation}\label{eq:CLT}
  \frac B{\sqrt D}\ \Longrightarrow\
             \sqrt F\,\frac{Z_1+i Z_2}{\sqrt2},
\end{equation}
where $Z_1,Z_2$ are independent standard real normals.
In this range, for $\alpha>1-F$ the limit of $p_M(\alpha)$
is the unique $p\in(0,1)$ solving
\begin{equation}\label{eq:expcurve}
               \alpha=1-F+F p(1-\log p).
\end{equation}
\end{thm}

The condition for \eqref{eq:CLT} holds in the Steinhaus
model. For arithmetic sums satisfying just \eqref{eq:height},
we prove the three assertions on $p_M$ by comparing only
second and fourth moments. We make no Gaussian approximation
to a character sum of length $q^{1/3}$ under uniform sampling.

\subsection{Character sums up to the dual length}

Here is the extension behind Theorem~\ref{th:opening}.
It uses two smooth variables in a determinant count, so
we state it separately from the result with multiplicative
coefficients.

\begin{thm}\label{th:full}
Use the family $\cX$ in Theorem~\ref{th:opening} and suppose
$Y=\min(M,q/M)\to\infty$. Take $b=1$, $X=\chi$,
$L_Y=\log Y$ and $1\le A\le L_Y^{C_0}$. Assume $w$
has norm one, support in a fixed compact subinterval of
$(0,\infty)$, supremum and total variation at most $L_Y^{C_1}$,
and satisfies \eqref{eq:flat}, \eqref{eq:decor} and
\begin{equation}\label{eq:derivative}
                      \int_\R t^2|W(t)|^4\dt\ll A .
\end{equation}
If $\log A/s_Y\to a_*\in[0,+\infty]$, the conclusions
of Theorems~\ref{th:law} and~\ref{th:mass} hold with
$D\sim M$, $\gamma=m=h_0=0$ and $s=s_Y$.
For \eqref{eq:CLT} and \eqref{eq:expcurve} the additional
condition is now $\log q/\log Y\to\infty$.
\end{thm}

The examples in \eqref{eq:weights} satisfy
\eqref{eq:derivative} by the stated bounds on $W$ at
$|t|\le C A$ and beyond. With $w=\ind_{(1,2]}$ we have
$a_*=0$. Now \eqref{eq:biased} gives \eqref{eq:openingdist},
\eqref{eq:p} gives \eqref{eq:opening}, and the moment
generating function of $|Z|$ gives \eqref{eq:openingmom}.
Section~\ref{sec:completion} also treats the interval
starting at zero.

\subsect{Phases and irreducible factors}
If $r(p)$ counts the roots of a squarefree polynomial with
$k$ irreducible factors over $\Q$, outside finitely many
primes, then $\kappa=k$. Consider the first weight in
\eqref{eq:weights}. When $k=1$ and $a=0$, a set of
probability tending to zero carries a fraction tending to one
of the second moment. With
$|a|=\exp((\log\log M)^{2/3})$ every fixed positive fraction
requires a probability bounded away from zero. For $k>1$ the
transition occurs about $|a|=(\log M)^{k-1}$. In
Section~\ref{sec:quotients} a single such phase, on the high
side of the transition, is used to test for a bias of either
sign in polynomial Chowla sums.

\subsection{Related results and method}

Harper's work on low moments of random multiplicative
functions \cite{HarperLow} gives the order of magnitude of
the moments up to order two and shows the importance of
orders at distance $O(1/\sqrt\ell)$ from two. See also his
work on typical character sums \cite{HarperUpper}.
His lower bounds for short character sums with multiplicative
weights \cite[Theorems~1 and~2]{HarperShort}, stated for
lengths at most $q^{0.499}$, use a comparison with the second
and fourth moments of a Perron integral restricted by barriers.
Our use of these two moments and of barriers follows this
principle. Harper also announces in \cite{HarperShort}
a companion treatment of low moments throughout the range of
unweighted character sums up to $0.99q$ (listed there as
reference~14, in preparation).

Dong, Wang, Zhang and Zhao \cite[Theorem~1.1]{DWZZ} obtain
order bounds from two to four for character sums when
$2\le M\le(q-1)/2$ and $Y\le\exp((\log q)^c)$ for a small absolute $c>0$.
They use Fourier completion for long sums with short
dual length. In the common range their logarithmic factor
$(\log Y)^{(k-1)^2}$ for moment order $2k$ is $\exp(v^2/2)$
at $k=1+v/s_Y$. Formula \eqref{eq:openingmom} determines
the limiting factor $2\Phi(v)$ in addition, for fixed
$v\ge0$, and also treats negative $v$.
At orders $2k$ with fixed $k\ge2$, Szab\'o
\cite[Theorem~1]{Szabo} gives lower bounds for the
unweighted moments up to length $q/2$. For high moments
with multiplicative weights under the generalized Riemann
hypothesis see \cite{DWZZHigh}.

For Steinhaus sums with coefficients of $\zeta^\beta$,
$1<\beta<2$, Hamdan \cite[Theorem~1.1]{Hamdan} bounds the
moments of orders up to $2/\beta$. The asymptotics in
\cite[Theorem~1.1]{High} for unweighted Steinhaus sums concern
fixed orders strictly above two. A Brownian maximum also
appears in \cite{Divisor,Pseudo}, for sums with a factor
$n^{-1/2}$ under ordinary sampling. Here we sample in
proportion to the squared modulus of a sum and study orders
approaching two from either side. For related uses of small
prime conditioning on a family of Dirichlet $L$-functions see
Atherfold \cite{Atherfold}. Gao and Zhao
\cite[Theorem~1.1]{GaoZhao} evaluate a twisted fourth
moment of $L$-functions for moduli $p^n$ with $p$ an odd
prime and $n\ge50$. Our calculation in
Section~\ref{sec:det} concerns finite sums and starts directly
from the product congruence.

For sums on short intervals, Caich
\cite[Theorems~1.1--1.3]{Caich} identified the scale
$\log(x/y)\asymp\sqrt{\log\log x}$ in low moments of
random multiplicative sums and obtained upper bounds for
character sums. For the Steinhaus sum on $[x,x+y]$ with
$y\to\infty$ and
$y=o(x)$, Harper, Soundararajan and Xu \cite[Theorem~1.1]{HSX}
prove a central limit theorem with a normalizing variance
asymptotic to
\[
        y\left(2\Phi\left(\frac{\log(x/y)}
                         {\sqrt{2\log\log x}}\right)-1\right).
\]
For the unweighted interval case of \eqref{eq:CLT} their
result already gives our variance, and recovers a nondegenerate
Gaussian even when the ratio to $y$ tends to zero.
For the corresponding real Gaussian result for Rademacher
functions in the range $x/\sqrt{\log x}\le y=o(x)$ see
Zhu and Zhang \cite[Theorem~1.1]{ZZ}.
See Soundararajan and Xu \cite{SX} for earlier criteria for
Gaussian limits and Xu \cite{Xu} for density restrictions on
sets of summation. For a nonconstant periodic weight $g$ of bounded
variation along a fixed irrational rotation satisfying a
Diophantine condition, Schlitt \cite[Theorem~1.3]{Schlitt}
characterizes convergence to a complex Gaussian of variance
$1-|\widehat g(0)|^2/\|g\|_2^2$ in his normalization.
Wang \cite[Theorem~2]{Wang} obtains a moment dichotomy for polynomial
phases involving rational approximation of the coefficients.
The frequency $a/(2\pi M)$ in \eqref{eq:weights} can tend
to zero as $M^{-1}(\log M)^{o(1)}$. We study the distribution
within this range of approximation to zero, including the
sizes carrying the missing variance.

\subsect{The proof}
We separate the small primes at $y$, with $\log y$ slightly
smaller than $\log M$. Under the square of a small prime
Euler product the logarithm has drift. The maximum over
prime cutoffs determines how much of the second moment stays
below a barrier. An ordinary probability bound shows where
the remainder can occur. To turn this into a statement about
the sum itself, we need a fourth moment below the barrier
that keeps the width $A$.

We evaluate all fixed even moments of this part in the
Gaussian range. At separated Mellin frequencies the several
tilted paths become independent, and we average their joint
normalization. For the other primes, a product equality gives
a matrix of factors. Fourier inversion on a spanning tree
of each component gives one saving per edge of the tree.
Every component larger than a single pair then contributes
a vanishing amount. The bounded prime degrees of the
polynomials used to impose the barriers allow the resulting
moments to be used in arithmetic averages. A final uniform
tail estimate yields \eqref{eq:moments} on both sides of two.

At $M=q^{1/2+o(1)}$ direct transfer of the fourth moment
fails. We keep the nonzero determinants in the congruence
between two products. Their local densities, after subtraction
of the principal character, lead to the same two-frequency
estimate that controls the independent model. Above this
range Fourier completion preserves the modulus of the Mellin
transform up to reflection and interchanges the lengths $M$
and $q/M$.

%% file: rough.tex
\section{Counting the part supported on large primes}\label{sec:rough}

We use the following scales throughout the proof,
\begin{equation}\label{eq:y}
  J=\lfloor\ell-(K+30)\log\ell\rfloor,\quad
  y_j=\exp(\e^j),\quad y=y_J,\quad
  d_0=\log y,\qquad R_0=L/\ell^{K+2}.
\end{equation}
For $1\le j\le J$ we use the primes up to $y_j$.
In particular $d_0\asymp L/\ell^{K+30}$. Call $u$ smooth
if all its prime factors are $\le y$ and call $v$ rough if
all its prime factors are $>y$. The integer 1 belongs to
both classes. The letter $\mass$ denotes the harmonic mass
of the smooth integers,
\begin{equation}\label{eq:mass}
 \mass=\sum_{u\ {\rm smooth}}\frac{r(u)}u
      =\prod_{p\le y}\mass_p,\qquad
 \mass_p=1+\sum_{j\ge1}\frac{r(p^j)}{p^j}.
\end{equation}
By \eqref{eq:primes}, partial summation and Mertens' product
theorem, writing $\gamma_E$ for Euler's constant, we have
\begin{align}
  \sum_{p\le x}\frac{r(p)}p&=\kappa\log\log x+O(1),\label{eq:mertens}\\
  \mass&=(1+o(1))\Gamma(\kappa)c_b
                        \e^{\gamma_E\kappa}d_0^\kappa .\label{eq:massas}
\end{align}
In particular the tails of $\sum_p(r(p)-\kappa)/p$ tend
uniformly to zero, which justifies the product in \eqref{eq:D}
and its uniform bounds.

\begin{lem}\label{lem:density}
On the logarithmic scale put masses $r(v)/v$ at $\log v$
for squarefree rough integers $v>1$ all of whose prime
factors are at most $M^2$. The resulting measure differs
in cumulative distribution by $O(\exp(-c_1\sqrt{d_0}))$
from $f(x)\dd x$, where
\begin{equation}\label{eq:f}
 f=\sum_{j\ge1}\frac{\nu^{*j}}{j!},\qquad
 \nu(x)=\frac{\kappa}{x}\ind_{(d_0,2L]}(x).
\end{equation}
Here $c_1>0$, convolution is on $\R$ and the measure has
no atom at zero. With $\widehat f(t)=\int f(x)\e^{-itx}\dd x$
one has
\begin{align}
 \|f\|_1 &\ll \ell^{O(1)},&
   |\widehat f(t)| &\ll\frac{\ell^{O(1)}}{1+L|t|},
                                             \label{eq:roughfourier}\\
 f(x)&=(1+o(1))\frac{c_b L^{\kappa-1}}{\mass}
                         &&(|x-L|\le 2R_0).\label{eq:roughvalue}
\end{align}
\end{lem}

\begin{proof}
On $(d_0,2L]$ the masses $r(p)/p$ at $\log p$ have cumulative
sums within $O(\exp(-c_2\sqrt{d_0}))$ of the integral of
$\nu$ by \eqref{eq:primes} and partial summation.
Both total masses are $O(\log\ell)$. Replacing one measure at
a time in a $j$-fold convolution costs at most the cumulative
error times $j(C\log\ell)^{j-1}$. Lists with a repeated
prime contribute at most
\[
  \binom j2(C\log\ell)^{j-2}
                       \sum_{p>y}r(p)^2/p^2\qquad(j\ge2).
\]
Summing after division by $j!$ proves the approximation.
The $L^1$ and total variation bounds on $f$ follow by
estimating one factor of each convolution in the desired norm
and the rest in $L^1$. The variation of $\nu$ is $O(1/d_0)$,
so that of $f$ is $\ell^{O(1)}/L$ at most. This proves
\eqref{eq:roughfourier} by integration by parts.

To compute $f$ on $(d_0,2L]$, remove the upper cutoff $2L$
in $\nu$, which has no effect there. Use $f_\infty$ for the
resulting locally finite sum and put
$G(x)=1+\int_0^x f_\infty(u)\dd u$ for $x\ge0$. Multiplying
a convolution by $x$ and summing the contributions of its
factors gives
\[
     x f_\infty(x)=\kappa G(x-d_0)\quad (x>d_0).
\]
For $x\ge2d_0$, the bound $G'/G\le\kappa/x$ and monotonicity
give $G(x-d_0)/G(x)=1+O(d_0/x)$. Hence
\[
   G(x)=C_\kappa(x/d_0)^\kappa(1+O(d_0/x)),
     \qquad C_\kappa\asymp 1.
\]
Indeed, integrate the logarithmic derivative of $G(x)/x^\kappa$
to infinity. The change of variable $x/d_0$ removes $d_0$
from the equation. For $s_0>0$ the Laplace transform gives
\[
 s_0\int_0^\infty \e^{-s_0 x}G(x)\dd x
     =\exp\left(\kappa\int_{s_0 d_0}^\infty \e^{-u}\frac{\dd u}u\right).
\]
As $s_0 d_0\to0$, the integral in the exponent before
multiplication by $\kappa$ is $-\log(s_0 d_0)-\gamma_E+o(1)$,
by the expansion of $\Gamma$ at zero. Comparing with the
asymptotic for $G$ gives
$C_\kappa=\e^{-\kappa\gamma_E}/\Gamma(1+\kappa)$.
The identity for $x f_\infty(x)$ and \eqref{eq:massas} give
\eqref{eq:roughvalue}. The estimates are uniform for the
indicated compact range of $\kappa$.
\end{proof}

We will integrate functions of bounded variation against
these measures. The cost of the cumulative error is at most
its supremum times the total variation of the test function,
including its endpoints. This applies also to mass at a
specified endpoint, by taking one-sided limits. For
nonnegative $r$ the Euler product gives, for fixed $B_0>0$,
\begin{align}
 \sum_{n\le M^{B_0}}\frac{r(n)}n(11/10)^{\Omega(n)}
                                       &\ll L^{O(1)},\label{eq:rankin}\\
 \sum_{\substack{n\le M^{B_0}\\p^2\mid n\ \text{for some }p>y}}
                            \frac{r(n)}n &\ll L^{O(1)}/y .\label{eq:repeated}
\end{align}
Here $\Omega$ counts prime factors with multiplicity. The
first bound follows by extending the sum to all integers
supported on $p\le M^{B_0}$. For the second, sum the
contribution of powers $p^j$, $j\ge2$, at one such prime.
The analogous cost of requiring a prime $q>y$ to divide $n$
is $\ll L^{O(1)}/q$.

\begin{cor}\label{cor:D}
We have
\[
              \sum_n r(n)|w(n/M)|^2
                         =(1+o(1))c_b M L^{\kappa-1}.
\]
\end{cor}
\begin{proof}
Split $n=uv$ uniquely with $u$ smooth and $v$ rough.
By \eqref{eq:rankin} and \eqref{eq:repeated} we can keep
$\Omega(u)\le\ell^2$ and $v$ squarefree at cost
$O(M\exp(-c_3\ell^2))$. For such $u$,
$\log u\le\ell^2d_0=o(R_0)$ and the support of $w$ forces
$|\log v-L|\le\ell^2d_0+C_1\ell<R_0/2$. Apply Lemma~\ref{lem:density} in $v$
to
\[
       x\longmapsto \exp(x+\log u-L)
                         |w(\exp(x+\log u-L))|^2.
\]
It has integral one and variation $L^{O(1)}$. Multiplication
by $M r(u)/u$ and summation over $u$, extending the smooth
harmonic mass to $\mass$ by the same Euler product argument
as in \eqref{eq:rankin}, proves the claim.
\end{proof}

%% file: cutoffs.tex
\section{A finite Mellin integral and transfer of moments}\label{sec:cutoffs}

\subsection{Orthogonality}

In the arithmetic models with prime $q$, set $b(q^j)=0$
for $j\ge1$ throughout the proof. This leaves $B$ unchanged.
Since $q>y$ for large $M$, it also leaves $\mass$ unchanged,
preserves \eqref{eq:primes} uniformly, and changes $c_b$ by
a relative $O(1/q)$. All the integers occurring with nonzero
coefficients in our character monomials are now coprime to $q$.

In the first arithmetic model orthogonality and
Corollary~\ref{cor:D} prove \eqref{eq:D}. For the second,
the terms $n\ne n'$ with $n'\equiv n\bmod q$ contribute in
absolute value at most
\[
  \ll \frac{M\log(2M)}{q H}\sum_n r(n)|w(n/M)|^2 .
\]
Indeed, the average over $\theta$ is $O(M/(H|n-n'|))$ on
the support, and one applies $2|uv|\le |u|^2+|v|^2$.
This also applies with $q=1$. The estimate proves
\eqref{eq:D} in the remaining arithmetic case. For Steinhaus
it follows directly by independence.

\subsect{A smooth majorant of the interval}
In the second arithmetic model we will work first with a
slightly modified law. In the coordinate $\theta=\theta_0+H u$
let $u$ have a probability density proportional to
\[
          \ind_{[-\epsilon,1+\epsilon]}*K_{\epsilon^2},
     \qquad K_\delta(u)=\delta^{-1}K_0(u/\delta),
              \qquad \epsilon=L^{-1}.
\]
Here $K_0$ is a nonnegative Schwartz function of integral one
whose Fourier transform is supported in $[-1,1]$. One may
take a normalized squared modulus of an inverse transform
supported in frequency in $[-1/2,1/2]$. This density is at
least $1-o(1)$ on $[0,1]$, and its Fourier transform vanishes
outside $[-L^2,L^2]$. Denote the modified expectation by
$\E^+$, keeping $\E^+=\E$ in the other two models.
For nonnegative functions we have
\begin{equation}\label{eq:domination}
                      \E F\le(1+o(1))\E^+F.
\end{equation}

Write $\E_{\rm S}$ for Steinhaus expectation. A monomial in
the phases and their conjugates reduces to $X(a)\ov{X(b')}$
for two positive integers $a,b'$ prime to $q$ when $q>1$.
If
\begin{equation}\label{eq:heighttransfer}
                  \max(a,b')<\Hi/(2L^2),
\end{equation}
its $\E^+$ expectation agrees exactly with its $\E_{\rm S}$
expectation. In fact $a\equiv b'\bmod q$ is required, and
in the second arithmetic model $a\ne b'$ would give
\[
          H|\log(a/b')|\ge qH/\max(a,b')>L^2 .
\]
For a pure character, the congruence already implies equality.

It follows that $\E^+|B|^2=\sum r(n)|w(n/M)|^2\sim D$.
Thus both the original and the square-weighted probability
measures have total variation distance $o(1)$ from their
modified counterparts, by \eqref{eq:domination} and equal total
mass after normalization. This permits transfer of weak limits.
We use domination separately for upper bounds on tails.

\subsection{Cutoffs}

In this and the next sections let $A\le T\le L^{C_2}$ with
$C_2$ fixed. Normally we take $T=A\exp(\ell^{1/4})$.
When proving a uniform tail estimate we also use larger $T$.
Let $\psi,\omega$ be smooth real functions taking values in
$[0,1]$, equal to one on $[-1/2,1/2]$ and supported in
$(-1,1)$. Write
\begin{align*}
 E(t)&=\sum_{\substack{u\ {\rm smooth}\\\Omega(u)\le\ell^2}}
                       b(u)X(u)u^{-1/2-it},\\
 \cV(t)&=\sum_{v\ {\rm rough,\ squarefree}}
     b(v)X(v)v^{-1/2-it}\psi\left(\frac{\log(v/M)}{R_0}\right),\\
 \cI(G)&=\sqrt M\int_{\R}\omega(t/T)W(t)M^{it}
                                    E(t)G(t)\cV(t)\dt .
\end{align*}
We also denote the last integral by $\cI_T(G)$ to display
its dependence on $T$.
For a polynomial $G(t)$ in the variables $X(p)p^{-it}$,
$p\le y$, and their conjugates, of total degree $O(\ell^9)$,
this last integral is a finite polynomial in phases.

\begin{lem}\label{lem:transfer}
For nonnegative integers $a,b'$ with $\max(a,b')\le h$,
where $h\ge2$ is fixed, the mixed moment
$\E^+\cI(G)^a\ov{\cI(G)}^{\,b'}$ agrees with the
Steinhaus moment provided $\Hi\ge M^{h+\ell^{-K}}$.
Moreover,
\begin{equation}\label{eq:approx}
 \E^+|B-\cI(1)|^2\ll D\left((A/T)^\xi+\exp(-c_4\ell^2)\right).
\end{equation}
\end{lem}

\begin{proof}
Every monomial in the integral is represented by a ratio
of integers at most $M\exp(R_0+O(\ell^9d_0))$ in the
numerator and $\exp(O(\ell^9d_0))$ in the denominator.
Consequently in a mixed moment each side has logarithm at
most $h L+hR_0+O_h(\ell^9d_0)$. This gives
\eqref{eq:heighttransfer}, even with the indicated small
margin. It also permits including $B$ itself in a second
moment with $\cI(1)$.

For \eqref{eq:approx}, put $g(x)=\e^{x/2}w(\e^x)$ and
$g_T(x)=\int\omega(t/T)W(t)\e^{-itx}\dt$ over $\R$.
By \eqref{eq:flat},
$\int_{\R}|g-g_T|^2\dd x\ll (A/T)^\xi$.
The coefficient of $b(uv)X(uv)$ in $\cI(1)$ is
\[
     \left(\frac M{uv}\right)^{1/2}
          \psi\left(\frac{\log(v/M)}{R_0}\right)
                 g_T(\log(uv/M))
\]
for the permitted $u,v$. For $B$ it is the same expression
with $g$ in place of $g_T$, since the cutoff $\psi$ equals
one on the relevant support. Omitted integers in $B$ cost
$O(D\exp(-c_4\ell^2))$ by \eqref{eq:rankin}
and \eqref{eq:repeated}. For each remaining $u$, sum over $v$
by Lemma~\ref{lem:density} with the squared difference
multiplied by $\psi^2$. The variation on the support is
$L^{O(1)}$ by the bounds on $w$, $T$, and Cauchy--Schwarz
in the defining integral of $g_T$ and its derivative.
The density is $O(L^{\kappa-1}/\mass)$ there. Summing
with $M r(u)/u$ and using \eqref{eq:mass} proves
\eqref{eq:approx}. This proof allows any endpoint convention
for the piecewise smooth examples.
\end{proof}

\subsect{Conditioning on the smooth part}
Only in the Steinhaus model do we use the full Euler product
\[
  \cE(t)=\prod_{p\le y}
      \left(1+\sum_{j\ge1} b(p^j)X(p)^j p^{-j(1/2+it)}\right).
\]
Its mean square is $\mass$. For every fixed $a\ge1$, taking
norms in this probability space,
\begin{equation}\label{eq:Euler}
   \|\cE(t)\|_a+\|E(t)\|_a\ll_a L^{O_a(1)},\qquad
       \|\cE(t)-E(t)\|_a\ll_a \exp(-c_5\ell^2).
\end{equation}
To see this insert $z^j$ in the $j$-th prime power term for
$|z|\le11/10$. For $p$ large the local $a$-th moment is
$1+O_a(1/p)$, by the zero mean of the linear term in the
expansion. The finitely many remaining local series converge
uniformly by \eqref{eq:primes}. Independence followed by
Cauchy's coefficient bound on $|z|=11/10$ proves both estimates.

For any of the polynomials $G$ used below write
\begin{equation}\label{eq:FourierH}
 \begin{aligned}
   H_G(t)&=\omega(t/T)W(t)E(t)G(t),&
   C_G(u)&=\psi(-u/R_0)\int_{\R}H_G(t)\e^{itu}\dt,\\
   I_G&=\mass^{-1}\int_{\R}|H_G(t)|^2\dt,&
   c_v&=\sqrt{M/v}\,b(v)C_G(\log(M/v))
                                \ind_{v\ {\rm rough,\ squarefree}} .
 \end{aligned}
\end{equation}
Then $\cI(G)=\sum_v c_v X(v)$ with $c_v$ fixed by the phases
at primes $\le y$. Its conditional mean square under Steinhaus
is $S_G=\sum_v |c_v|^2$. If the fixed moments of $E(t)G(t)$
are bounded by powers of $L$, uniformly in $t$, then
\begin{equation}\label{eq:condupper}
          \frac{S_G}{D}\le (1+o(1))I_G+\cR_G,\qquad
       \|\cR_G\|_a\ll_a\exp(-c_6\sqrt{d_0})
\end{equation}
for each fixed $a\ge1$ for which sufficiently many moments
are bounded. In fact Lemma~\ref{lem:density} gives
\begin{equation}\label{eq:condmain}
  \frac{S_G}{D}=(1+o(1))\frac1{\mass}
                         \int_{\R}|C_G(u)|^2\dd u+\cR_G .
\end{equation}
Here the multiplicative error is bounded uniformly in the
phases. The additive error follows because the supremum
norms of $C_G$ and its first derivative have fixed moments
at most $L^{O(1)}$, directly from \eqref{eq:FourierH}.
Thus the variation has the required bound on an interval of
length at most $2R_0$. Plancherel gives \eqref{eq:condupper}.

%% file: barriers.tex
\section{A barrier for the small primes}\label{sec:barriers}

Call $z$ admissible if $0<F_\gamma(z)<1$. Use first a fixed
admissible $z$. In the tail estimates we also use varying $z$
with $|z|\le C_3\sqrt\ell$ and $m+zs\ge0$. Define
\begin{equation}\label{eq:barrier}
 S_j(t)=\Re\sum_{p\le y_j}\frac{b(p)X(p)}{p^{1/2+it}},
       \qquad U_j(z)=\frac{(\kappa+1)j+m+zs}{2}
                         \quad (1\le j\le J).
\end{equation}
For fixed admissible $z$ we have $m+zs>0$ eventually,
by \eqref{eq:limits}. The coefficient of $j$ in
\eqref{eq:barrier} accounts for the growth in the number
of frequencies as well as that of the Euler product.

\subsection{Polynomial realization}

There is a polynomial $G_z(t)$ in the $S_j(t)$, of total
degree $O(\ell^9)$, with the following properties on
$\max_j|S_j(t)|\le R=\ell^6$.
\begin{itemize}
\item It has values in $[0,1]$.
\item It differs from one by at most $J\exp(-\ell^2)$
if $S_j(t)\le U_j(z)$ at every $j$.
\item It is at most $\exp(-\ell^2)$ if any
$S_j(t)>U_j(z)+1$.
\end{itemize}
Indeed, for the $j$-th factor use the coordinate
$S=R\cos\theta$ and convolve the even indicator of
$R\cos\theta\le U_j(z)+1/2$ with the periodic kernel
proportional to
\[
  \left|\frac{\sin(n\theta/2)}{n\sin(\theta/2)}\right|^{2d},
       \quad n=\lceil100R\rceil,\quad d=\lceil 10\ell^2\rceil .
\]
Normalize to integral one. Its unnormalized integral is
$\gg1/(n\sqrt d)$ by restricting to $|\theta|\le 1/(n\sqrt d)$.
For $1/(2R)\le|\theta|\le\pi$ the base is at most $2\pi R/n$.
This gives the stated errors since $R\cos\theta$ is
$R$-Lipschitz. Each convolution is a polynomial in
$\cos\theta$ of degree at most $nd$. Multiply the $J$ factors.

In the Steinhaus model the moment generating series for a
single real summand of $S_j$ is bounded coefficient by
coefficient by $\exp(x^2r(p)/(4p))$ in the real parameter
$x$, by the circle integral. Thus
\begin{align}
 \E_{\rm S}|S_j(t)|^{2a}
   &\le\frac{(2a)!}{4^a a!}(\kappa j+C)^a
                     &&(a\in\N),\label{eq:mgf}\\
 \Pp_{\rm S}\left(\max_j |S_j(t)|>x\right)
   &\le 2J\exp(-x^2/(\kappa J+C)) &&(x>0).\label{eq:cube}
\end{align}
Outside the cube, the Chebyshev bound for polynomials bounded
on a segment bounds $|G_z|$ by
$(2\max_j |S_j|/R)^{O(\ell^9)}$. Integration of
\eqref{eq:cube} shows that every fixed absolute moment there
is $O(\exp(-c_7\ell^{11}))$. This remains negligible after
multiplication by any fixed number of factors from
\eqref{eq:Euler} by H\"older's inequality. We can therefore
replace $E$ by $\cE$ and ignore values outside the cube
in all fixed Steinhaus moments below, with absolute error
$O(\exp(-c_8\ell^2))$ at any fixed list of times. The constants
are uniform in the indicated ranges of $z$ and the times.

Put
\begin{equation}\label{eq:pieces}
    B_z=\cI(G_z),\qquad B_z^-=\cI(1-G_z),\qquad
                   B_z+B_z^-=\cI(1).
\end{equation}
We use $H_z,C_z,I_z,S_z^{\,\rm var}$ for
$H_{G_z},C_{G_z},I_{G_z},S_{G_z}$ in
\eqref{eq:FourierH}--\eqref{eq:condmain}. The superscript
distinguishes the conditional variance from the prime sums
in \eqref{eq:barrier}.

\subsection{The tilted path}

At each $t$ give the small primes the probability density
$|\cE(t)|^2/\mass$ relative to Steinhaus. Under this law they
remain independent. Expanding one local factor shows that
the mean and variance of the contribution of $p$ to
$S_j(t)$ equal
\begin{equation}\label{eq:tilt}
    \frac{r(p)}p+O(p^{-3/2}),\qquad
    \frac{r(p)}{2p}+O(p^{-3/2})
\end{equation}
respectively. Indeed, the linear term in the local density
is twice the real summand, whose untilted second moment is
$r(p)/(2p)$. Finitely many small primes are covered by
enlarging the constants.

The polygonal path taking value zero at zero and value
$2(S_j(t)-\kappa j)/s$ at $j/J$ converges in law on $[0,1]$
to standard Brownian motion. To see this, the independent
increments over the prime blocks have uniformly bounded
centered fourth moments, since the total variance in a
block is bounded by \eqref{eq:mertens} and the summands are
bounded. The mean is $\kappa j+O(1)$ and the accumulated
variance is $\kappa j/2+O(1)$ at step $j$ by
\eqref{eq:tilt}. Lyapunov's theorem gives the finite
dimensional limits. For tightness, the fourth moment of a
centered sum over $b'$ blocks is $O((b')^2)$. After scaling
and linear interpolation this gives a fourth moment
$O(|u-u'|^2)$ for increments of the centered paths, including
distances below $1/J$ by linearity inside each step.
The deterministic changes from centering are uniformly
$o(1)$.

The maximum relevant to the barrier is
\begin{equation}\label{eq:path}
      \max_{1\le j\le J}
       \left(\frac{2(S_j(t)-\kappa j)}s+
                         \frac{(\kappa-1)j-m}{s}\right).
\end{equation}
For finite $\gamma$ this tends in law to $V_\gamma$ by
continuity, since the omission of time zero affects the
maximum by $o(1)$ in probability. For $\gamma=+\infty$
the penalty outside each fixed neighborhood of 1 tends
uniformly to $-\infty$, while its value at $J$ is $o(1)$
since $\ell-J=O(\log\ell)$. Tightness then gives the
terminal normal law. The width one of the transition of
$G_z$ changes the threshold for \eqref{eq:path} by at most
$2/s$. Consequently for fixed admissible $z<z'$,
\begin{equation}\label{eq:one}
 \frac1\mass\,\E_{\rm S}|E(t)G(t)|^2 \ \longrightarrow\
 \begin{cases}
  F_\gamma(z)&G=G_z,\\
  1-F_\gamma(z)&G=1-G_z,\\
  F_\gamma(z')-F_\gamma(z)&G=G_{z'}-G_z .
 \end{cases}
\end{equation}
We have used nested limiting events for the last line.
These expectations are independent of $t$ by rotation.
If $T/A\to\infty$, integration against
$|\omega(t/T)W(t)|^2\dt$ gives the same limits for
$\E_{\rm S}I_G$.

\subsect{The mean square after conditioning}
For each of the three polynomials in \eqref{eq:one},
\begin{equation}\label{eq:L1variance}
              \E_{\rm S}|S_G/D-I_G|=o(1).
\end{equation}
Indeed, the loss from $\psi$ in \eqref{eq:condmain} is
bounded using Plancherel by
\[
          \frac4{R_0^2\mass}
                \E_{\rm S}\int_\R |H'_G(t)|^2\dt=o(1).
\]
To justify the last estimate, reduce the monomials of $E G$
to rational numbers $a/b'$. The frequency of the corresponding
monomial in $t$ is $-\log(a/b')$, of size $O(\ell^9 d_0)$.
Distinct reduced rationals are orthogonal, so the mean
square of the derivative is at most $O(\ell^{18}d_0^2)$
times the mean square. Also $\int_\R |W'(t)|^2\dt=O(\ell^2)$
by $|\log u|=O(\ell)$ on the support and Plancherel.
Thus the numerator before division by $R_0^2\mass$ is
$O((\ell^2+\ell^{18}d_0^2)\mass)=o(R_0^2\mass)$.
Together with Lemma~\ref{lem:transfer} this gives
\begin{equation}\label{eq:L2pieces}
 \begin{split}
 \E^+ |B_z|^2/D&=F_\gamma(z)+o(1),\\
 \E^+ |B_z^-|^2/D&=1-F_\gamma(z)+o(1),\\
 \E^+ |B_{z'}-B_z|^2/D&=F_\gamma(z')-F_\gamma(z)+o(1).
 \end{split}
\end{equation}

\subsection{Localization and uniform estimates}

For all the permitted $z$ there is an event $\cA_z$ with
\begin{align}
  \Pp^+(\cA_z)&\ll T\ell^{O(1)}\exp(-m-zs),\label{eq:exception}\\
 \E^+\ind_{\cA_z^c}|B_z^-|^2&\ll D\exp(-c_9\ell^2).
                                                       \label{eq:outside}
\end{align}
Take the union of the events
$\sup_{|t|\le T}|S_j(t)|>U_j(z)$.
Off this union the polynomial $1-G_z$ has modulus at most
$J\exp(-\ell^2)$. Cauchy--Schwarz in the integral and the
bound $\E^+|E(t)\cV(t)|^2\ll L^{O(1)}$ from orthogonality
and \eqref{eq:rankin} give \eqref{eq:outside}.

The moment bound \eqref{eq:mgf} is valid under $\Pp^+$
for $a=O(\ell^2)$ by \eqref{eq:heighttransfer}. For $S'_j$
it holds with an extra $\exp(2aj)$ since $\log p\le\e^j$.
The fundamental theorem of calculus applied to $|S_j|^{2a}$,
followed by H\"older and Stirling, gives
\[
  \E^+\sup_{|t|\le T}|S_j(t)|^{2a}
      \ll (1+Ta\e^j)
                  \left(\frac{a(\kappa j+C)}{\e}\right)^a.
\]
Use the nearest positive integer to $U_j(z)^2/(\kappa j+C)$,
which is $O(\ell^2)$. Rounding costs a bounded factor,
as $U_j(z)\gg j$ and $\kappa$ is bounded above and below.
Now
\[
  \frac{U_j(z)^2}{\kappa j+C}
       \ge 2U_j(z)-\kappa j-C=j+m+zs-C.
\]
Markov's inequality and summation over $j$ give
\eqref{eq:exception}.

We also need bounds when $z$ is far from the center. For
$1\le x\le C_4\sqrt\ell$, with $C_4$ fixed and $C_3$
chosen large enough, one has
\begin{align}
       \E^+|B^-_{x/2}|^2/D&\ll\exp(-c_{10}x^2),\label{eq:posz}\\
       \E^+|B_{-x/2}|^2/D&\ll\exp(-c_{10}x^2)
                              \qquad(m\ge 3xs/4).\label{eq:negz}
\end{align}
It suffices by \eqref{eq:condupper} and transfer to prove
these bounds at one time under the tilted law. The local
summands are independent and have ranges of length at most
$2|b(p)|/\sqrt p$. For their centered partial sums, the
probability of a maximum above $b'>0$ or a minimum below
$-b'$ is at most $2\exp(-c(b')^2/\ell)$. Indeed the
exponential of a centered partial sum with real parameter
$\lambda$ is a nonnegative submartingale and its terminal
expectation is at most $\exp(C\lambda^2\ell)$ by Hoeffding's
lemma and \eqref{eq:mertens}. Optimize in $\lambda$ for
each sign. In \eqref{eq:posz},
$m-(\kappa-1)j\ge0$, so a crossing of the upper barrier
requires a centered fluctuation at least $xs/4-O(1)$.
For \eqref{eq:negz}, necessarily $\kappa>1$ and the barrier
at $J$ requires a downward fluctuation at least
$xs/4-O(\log\ell)$ to stay below it, even allowing the
transition of width one. The polynomial and Euler product
errors are negligible in both cases.

%% file: separation.tex
\section{Several frequencies under the barrier}\label{sec:separation}

From here through Section~\ref{sec:matrices} expectations
without a superscript are taken in the Steinhaus model.
For any permitted $z$ put
\[
                        \Delta_z=\exp(m+zs)/A .
\]
For a fixed admissible $z<a_*$ one has
$\Delta_z\le\exp(-c s)$ for some $c>0$, and also
$A\ge\exp(c s)$, with $c$ reduced if necessary.
These two facts determine when the following bounds give
asymptotics.

\begin{prop}\label{prop:frequencies}
For each fixed positive integer $h$,
\begin{align}
  \E I_z^h &\ll_h \ell^{O_h(1)}(1+\Delta_z)^{h-1},
                                                    \label{eq:integrated}\\
 \frac1{\mass^h}\E\int_{\R}|H_z(t)|^{2h}\dt
           &\ll_h \ell^{O_h(1)}(L\Delta_z)^{h-1}.
                                                    \label{eq:same}
\end{align}
For fixed admissible $z<a_*$ and $T/A\to\infty$ one has
\begin{equation}\label{eq:Ilimit}
                  \E I_z^h=F_\gamma(z)^h+o(1).
\end{equation}
\end{prop}

\subsection{Groups of close frequencies}

The prime estimate used in this section is
\begin{equation}\label{eq:osc}
 \left|\sum_{w_1<p\le w_2}\frac{r(p)}p\cos(v\log p)\right|
                    \ll 1+\log\log(3+|v|)
       \quad(w_2\ge w_1\ge 2,\ |v|\log w_1\ge 1/2).
\end{equation}
Up to $\log p=C\log^2(3+|v|)$ use \eqref{eq:mertens}.
Above it partial summation using \eqref{eq:primes}, with
$C$ sufficiently large, leaves a bounded error. The integral
of $\cos(vx)/x$ over the remaining range is bounded by
integration by parts. The right side in \eqref{eq:osc}
is $O(1+\log\ell)$ for $|v|\le 2T$.

Given $t_1,\ldots,t_h\in[-T,T]$, take $j_1=0$. For $i>1$
let $\delta_i=\min_{a<i}|t_i-t_a|$. Take $j_i=0$ if
$\delta_i\ge1$. Otherwise take
\[
      j_i=\min\{J,\lceil\log(1/\delta_i)\rceil\},
              \quad\text{with }j_i=J\text{ when }\delta_i=0 .
\]
We claim that
\begin{equation}\label{eq:jointbound}
 \frac1{\mass^h}\E\prod_{i=1}^h |E(t_i)G_z(t_i)|^2
       \ll_h \ell^{O_h(1)}
                \prod_{i:j_i>0}\exp(j_i+m+zs).
\end{equation}

Replace the $E$ by $\cE$ and discard the part outside
the cubes as justified after \eqref{eq:cube}.
For $j_i>0$ the part with $S_{j_i}(t_i)>U_{j_i}(z)+1$
is negligible by the polynomial bound and \eqref{eq:Euler}.
Majorize the remaining indicator by
$\exp(2U_{j_i}(z)+2-2S_{j_i}(t_i))$. The expectation now
factors over the primes. At $p$, call $i$ removed if
$j_i>0$ and $p\le y_{j_i}$. In the local density
$|\cE_p(t_i)|^2$ the exponential cancels the linear term for
a removed index. Its product then has constant coefficient
$1+O(p^{-3/2})$, since the order $1/p$ term $r(p)/p$
is canceled by minus twice the mean square of the real
summand. For the other indices the linear terms remain.
After division by $\mass_p^h$ the local mean is
\[
  1-\#\{\text{removed }i\}\frac{r(p)}p
   +\frac{2r(p)}p
      \sum_{\substack{a<i\\a,i\ {\rm both\ remaining}}}
                    \cos((t_i-t_a)\log p)+O_h(p^{-3/2}).
\]
The product of the cosine contributions is bounded in
the exponential by \eqref{eq:osc}. Indeed, for $a<i$,
if $j_i=J$ the pair never remains, and otherwise
$|t_i-t_a|\log p$ is at least one above the cutoff when
$j_i>0$. If both indices have cutoff zero the distance
is at least one. The finitely many small primes cost a
bounded factor. By \eqref{eq:mertens} each positive $j_i$
therefore contributes at most a constant times
$\exp(2U_{j_i}(z)-\kappa j_i)=\exp(j_i+m+zs)$,
apart from the powers of $\ell$. This proves
\eqref{eq:jointbound}.

Write $\ds\nu_A(t)=|W(t)|^2\dt$, a probability measure of
density $O(1/A)$. In the integration over $t_i$, given
$t_1,\ldots,t_{i-1}$, the region with specified $j_i>0$
has measure $O_h(\exp(-j_i)/A)$. Integrating in reverse order
for each list of $j_i$, and summing the lists, proves
\eqref{eq:integrated}. If all times are equal, $j_i=J$ for
$i>1$. Now $\e^J\le L$ and
$\int |W|^{2h}\dt\ll_h A^{1-h}$, proving \eqref{eq:same}.
For fixed $z<a_*$ the integrated contribution from lists
with any positive $j_i$ tends to zero.

\subsection{Separated frequencies}

Suppose the $t_i$ have pairwise distances at least one
and $|t_i|\le T$. Put
\begin{equation}\label{eq:jointnormal}
          R_y(\mathbf t)=\frac{\E\prod_i|\cE(t_i)|^2}{\mass^h}.
\end{equation}
Taking the product of the local expressions above with
no removals gives
$\ell^{-O_h(1)}\ll R_y(\mathbf t)\ll\ell^{O_h(1)}$.
For the lower bound note that at each of the finitely many
small primes the local analytic function has constant term
one. The squared modulus of a product of its rotations has
mean at least one by orthogonality. This also ensures
uniformity for varying coefficients.

Tilt at all $h$ times together by the product of the
$|\cE(t_i)|^2$ divided by its expectation. The primes are
still independent. For the $i$-th prime sum the contribution
at $p$ has mean
\[
  \frac{r(p)}p\left(1+\sum_{a\ne i}
               \cos((t_i-t_a)\log p)\right)+O_h(p^{-3/2}).
\]
The covariance for $i,a$, including $i=a$, is
$r(p)\cos((t_i-t_a)\log p)/(2p)+O_h(p^{-3/2})$.
These follow from the same local expansion. The oscillating
partial sums are uniformly $O_h(1+\log\ell)$ by
\eqref{eq:osc}. Thus after the scaling in \eqref{eq:path}
they disappear from the means and the cross covariances.
The fourth moment bound on centered prime blocks used in
Section~\ref{sec:barriers} is uniform under this tilt.
Applying the same argument to each real linear combination
of the processes gives $h$ independent Brownian motions in
the limit. This holds along every sequence of separated
times, hence uniformly in those times. The lower bound on
$R_y$ allows all the polynomial and truncation errors as
before. We obtain
\begin{equation}\label{eq:jointF}
 \frac1{\mass^h}\E\prod_i|E(t_i)G_z(t_i)|^2
                =R_y(\mathbf t)(F_\gamma(z)^h+o(1))
\end{equation}
for fixed admissible $z$.

\subsection{The average of the normalizing factor}

Let $\ds\mu(t)=|\omega(t/T)|^2\ds\nu_A(t)$ and
$\mathcal D_h=\{\mathbf t:|t_i-t_a|\ge1 \ (a<i)\}$.
We show that, if $A\ge\exp(c s)$ and $T/A\to\infty$,
\begin{equation}\label{eq:Raverage}
       \int_{\mathcal D_h}R_y(\mathbf t)
                      \prod_{i=1}^h\ds\mu(t_i)=1+o(1).
\end{equation}
By \eqref{eq:decor} and convolution with the Fourier transform
of $|\omega(t/T)|^2$,
\[
       \left|\int \e^{itv}\dd\mu(t)\right|\ll (1+A|v|)^{-1}.
\]
Indeed a shift by $u/T$ in $v$ costs at most $1+|u|$
in this bound, since $T\ge A$. The total mass of $\mu$
is $1+o(1)$ by \eqref{eq:flat}.

Put $D_0=\exp(C_5\ell^2)$ with $C_5$ large enough in terms
of $C_2$ and \eqref{eq:primes}. On the separated set within
the support of $\mu$, we have
\[
           R_y(\mathbf t)=(1+o(1))R_{D_0}(\mathbf t),
\]
where the latter product uses only primes up to $D_0$,
each normalized by its own $\mass_p^h$. For each pair
the sum of $r(p)\cos((t_i-t_a)\log p)/p$ over $D_0<p\le y$
is $o(1)$ uniformly, since the oscillatory integral is
$O(1/\log D_0)$ and the error from \eqref{eq:primes} is
$O((1+2T)\exp(-c'\sqrt{\log D_0}))$. The terms of order
$p^{-3/2}$ are summable. Everywhere, including close times,
$R_{D_0}\ll_h\ell^{O_h(1)}$ by the local expansions.
Thus extending its integral to all times costs
$O_h(\ell^{O_h(1)}/A)=o(1)$.

For clarity we give an absolute Fourier series argument for
this last product. At $p$ expand the normalized squared
modulus on the circle as
\[
   \frac1{\mass_p}\left|1+\sum_{a\ge1}
           b(p^a)p^{-a/2}\e^{ia\theta}\right|^2
       =\sum_{d\in\Z} c_p(d)\e^{id\theta}.
\]
Then $c_p(0)=1$ and
$|c_p(d)|\ll(1+|d|)^{C_6}p^{-|d|/2}$ for $d\ne0$.
In the local joint mean we multiply $h$ such expansions,
retaining only vectors with $\sum_i d_i=0$. Each frequency
coordinate in the product over $p$ has the form $\log(m_1/m_2)$
up to a sign, with $(m_1,m_2)=1$. By unique factorization
the constant term in all coordinates is one.

Consider a nonzero frequency in a specified coordinate.
At a prime where its exponent is $d\ne0$, summing the
absolute coefficients over all other coordinates costs
at most
\[
          C_h(1+|d|)^{C_h}p^{-|d|}.
\]
Indeed the other absolute exponents sum to at least $|d|$,
and the number and weights of choices with given sum grow
at most polynomially in that sum. For $d=0$ the cost is
$1+O_h(1/p)$, since a nontrivial vector has at least two
nonzero entries. Choose a fixed integer $B_0$ so large
that the $B_0$-fold divisor function $\tau_{B_0}(p^a)$
dominates $C_h(1+a)^{C_h}$ for all $a\ge1$. Such an integer
exists from the binomial formula, first for large $a$
then by increasing it for the remaining $a$.
The total absolute contribution from the specified coordinate
is at most $\ell^{O_h(1)}$ times
\begin{equation}\label{eq:rationalmass}
 \sum_{\substack{m_1\ne m_2\\p\mid m_1m_2\ \Rightarrow\ p\le D_0}}
 \frac{\tau_{B_0}(m_1)\tau_{B_0}(m_2)}
            {m_1 m_2(1+A|\log(m_1/m_2)|)} .
\end{equation}
We dropped coprimality after the majorization. For either
integer above $\exp(\ell^4)$ the sum is
$O(\ell^{O_h(1)}\exp(-\ell^4/\log D_0))$ by inserting
the power $1/\log D_0$ of that integer, since the harmonic
Euler products with this shift are polynomial in $\ell$.
For ratios outside $[1/2,2]$ the cost is $O(\ell^{O_h(1)}/A)$.
For comparable distinct integers, apply $2ab\le a^2+b^2$
to $a=\tau_{B_0}(m_1)/m_1$ and $b=\tau_{B_0}(m_2)/m_2$.
For fixed $m_1$ the sum of the reciprocal last factors
over $m_2\ne m_1$ in this range is $O(m_1\log(2m_1)/A)$.
The bound
\[
       \sum_{n\le x}\tau_{B_0}(n)^2/n\ll(\log(2x))^{O_h(1)}
\]
follows from the Euler product. Thus this part too is
$O_h(\ell^{O_h(1)}/A)$. Summing over the $h$ choices of
a nonconstant coordinate proves \eqref{eq:Raverage}.
Together with \eqref{eq:jointF} and the close frequency
estimate this proves \eqref{eq:Ilimit}, hence
Proposition~\ref{prop:frequencies}.

%% file: matrices.tex
\section{Factor matrices and the moments below the barrier}\label{sec:matrices}

\begin{prop}\label{prop:matrices}
For all the permitted $z$ and all fixed integers $h\ge2$,
\begin{equation}\label{eq:coarseh}
     \frac{\E_{\rm S}|B_z|^{2h}}{D^h}
           \ll_h\ell^{O_h(1)}(1+\Delta_z)^{h-1}.
\end{equation}
For fixed admissible $z<a_*$ and $T/A\to\infty$,
\begin{equation}\label{eq:sharpH}
    \frac{\E_{\rm S}|B_z|^{2h}}{D^h}
                         =h! F_\gamma(z)^h+o(1).
\end{equation}
For fixed distinct nonnegative integers $a,b'$,
$\E_{\rm S} B_z^a\ov{B_z}^{\,b'}=0$ for all sufficiently
large $M$. The corresponding modified arithmetic moments
are identical when the height permits transfer in
Lemma~\ref{lem:transfer}.
\end{prop}

We prove the proposition conditioning on the small primes.
Throughout this section $c_v$ is defined by \eqref{eq:FourierH}
with $G=G_z$, so that
\[
           B_z=\sum_v c_v X(v),\qquad S_z^{\,\rm var}=\sum_v|c_v|^2.
\]
Every $v$ here has logarithm in $[L-R_0,L+R_0]$.
For unequal fixed numbers of factors on the two sides,
equality of products is impossible for large $M$, proving
the assertion on mixed moments.

\subsection{The graphs}

In the $2h$-th moment the equality of products is
\begin{equation}\label{eq:factor}
                 v_1\cdots v_h=v'_1\cdots v'_h.
\end{equation}
First suppose the common product is squarefree. Each prime
belongs to a unique pair of positions, one on each side.
Put $d_{ij}=(v_i,v'_j)$, so that
$v_i=\prod_j d_{ij}$ and $v'_j=\prod_i d_{ij}$. Draw an
edge from row $i$ to column $j$ if $d_{ij}>1$. There are
no isolated vertices. Every component has equally many
rows and columns, since it gives equality of the corresponding
subproducts and $R_0=o(L)$. A component consisting of a
single edge is an identical pair. Graphs consisting entirely
of such pairs are precisely the $h!$ matchings.

The terms with a repeated prime in the common product are
negligible in absolute mean, as are all errors from subsequently
dropping coprimality between distinct edges. Here is a bound
covering both statements. For the original moment any prime
appearing on the left occurs in a nonempty subset of positions
and on the right in a subset of the same size $j$. Its
contribution in absolute value after extracting $M^h$ and
the factors $C_z$ is $(r(p)/p)^j$. Thus the total harmonic
weight with at least one $j\ge2$ is at most
\[
   \ll_h\prod_{y<p\le M^2}(1+C_h/p)
                            \sum_{p>y} C_h/p^2\ll_h L^{O_h(1)}/y.
\]
The same bound works when allowing the same prime on
several edges, by choosing a subset of the $h^2$ edges.
The supremum of $|C_z|$ has each fixed moment bounded by
a power of $L$, by \eqref{eq:Euler}, \eqref{eq:cube} and
\eqref{eq:FourierH}. These errors, after multiplication by
$M^h$ and division by $D^h$, are $O_h(L^{O_h(1)}/y)$
in mean. In particular all matchings together give
\begin{equation}\label{eq:match}
             h!\,\E_{\rm S}\left(S_z^{\,\rm var}/D\right)^h
                   +o(1)
\end{equation}
in the normalized moment. The same estimate covers repeated
entries in the matching calculation.

For a graph which is not a matching, the product of the
coefficients involving $b$ on both sides is
$\prod_{i,j} r(d_{ij})$ before removing coprimality.
On each edge the harmonic mass is therefore $r(d)/d$
for a squarefree rough $d>1$. Prime factors can be restricted
to $p\le M^2$ by the support of $C_z$. By
Lemma~\ref{lem:density}, after removing coprimality the
contribution of this graph, before dividing by $D^h$, is
$M^h$ times the expectation of
\begin{equation}\label{eq:graph}
  \int
      \prod_{i=1}^h C_z\left(L-\sum_{j:ij\in E}u_{ij}\right)
      \prod_{j=1}^h \ov{C_z\left(L-\sum_{i:ij\in E}u_{ij}\right)}
                       \prod_{ij\in E} f(u_{ij})\dd u_{ij}
\end{equation}
up to $o(D^h)$. Here $E$ denotes the set of edges.
Indeed, for each replacement the other measures have mass
at most $\ell^{O_h(1)}$. The variation in the replaced
variable has mean bounded by $L^{O_h(1)}$, using the
supremum bounds for $C_z,C'_z$ as in \eqref{eq:condmain}
over an interval of length $O(L)$. This justifies the
replacement even for edges occupying an entire row or column.

\subsection{One spanning tree per component}

The gain from \eqref{eq:graph} depends on the number of
components. For a component with $b'$ rows and $b'$ columns,
we claim the absolute bound
\begin{equation}\label{eq:component}
       \frac{\ell^{O_h(1)}}{L^{2b'-1}}
                     \int_{\R}|H_z(t)|^{2b'}\dt
\end{equation}
for its integral with the small primes fixed.

Write $C_z(u)=\int_{\R}\widehat C_z(t)\e^{itu}\dt$.
Then $\widehat C_z$ is the convolution of $H_z$ with a
Schwartz function at scale $1/R_0$, arising from $\psi$.
In particular for each fixed $a\ge1$ and $B'>0$,
\begin{equation}\label{eq:convolution}
   \|(1+|t|/T)^{B'}\widehat C_z(t)\|_a\ll_{a,B'}\|H_z\|_a
\end{equation}
by the support of $H_z$ and Young's convolution inequality.
Insert these transforms into the component integral. Each
edge now contributes $\widehat f(t_i-t'_j)$, each vertex
a factor of $\widehat C_z$ or its conjugate, and the remaining
phases have modulus one. Keep the denominator from
\eqref{eq:roughfourier} on the edges of a spanning tree,
bounding the other edge factors by $\ell^{O(1)}$.
On a tree edge with endpoints of frequencies $t,t'$ write
$\lambda=t-t'$. Since
\[
             1+|\lambda|/T\le(1+|t|/T)(1+|t'|/T),
\]
we may use the kernel
$(1+L|\lambda|)^{-1}(1+|\lambda|/T)^{-2}$ on each such
edge if we insert at most $2h$ powers of $1+|t|/T$ at
each vertex.

The tree differences and one chosen root frequency are a
linear change of variables of determinant of absolute value
one. For fixed differences all vertex frequencies are
translates of the root frequency. In the root integral
apply H\"older with exponent $2b'$ at every vertex, then
\eqref{eq:convolution}. For each of the $2b'-1$ differences
use
\[
     \int_\R\frac{(1+|\lambda|/T)^{-2}}{1+L|\lambda|}\dd\lambda
                 \ll L^{-1}\log(2+LT)\ll \ell/L .
\]
This proves \eqref{eq:component}. In particular the factors
$C_z$ have been integrated before taking the absolute values
of their transforms. Taking absolute values in
\eqref{eq:graph} at the outset would lose the cancellation
needed here.

\subsection{Combining components}

Let the graph have $c$ components, with $b_i$ rows each,
so $\sum b_i=h$. Define
\[
           J_b'=\frac{1}{\mass^b}\int_\R|H_z(t)|^{2b}\dt,
                         \qquad J_1'=I_z .
\]
By interpolation in $t$, followed by H\"older in probability,
\[
 \E_{\rm S}\prod_{i=1}^c J'_{b_i}
   \le (\E_{\rm S}J'_h)^{(h-c)/(h-1)}
                        (\E_{\rm S}I_z^h)^{(c-1)/(h-1)} .
\]
Indeed the powers of $J'_h$ sum to $(h-c)/(h-1)$ and the
powers of $J'_1$ to $h(c-1)/(h-1)$. Applying
\eqref{eq:integrated}, \eqref{eq:same} and
\eqref{eq:component}, the normalized graph contribution is
bounded, up to $o(1)$, by
\begin{align}
  &\ell^{O_h(1)}\left(\frac{M\mass}{D}\right)^h
       L^{-(2h-c)}(L\Delta_z)^{h-c}(1+\Delta_z)^{c-1}
       \nonumber\\
  &\hspace{35mm}\ll_h
       \ell^{O_h(1)}\Delta_z^{h-c}(1+\Delta_z)^{c-1}.\label{eq:graphbound}
\end{align}
Here $M\mass/D\ll L$ by \eqref{eq:massas} and \eqref{eq:D}.
There are finitely many graphs at fixed $h$.

For matchings, \eqref{eq:condupper} and \eqref{eq:integrated}
bound \eqref{eq:match} as in \eqref{eq:coarseh}.
When $z<a_*$ is fixed and admissible, \eqref{eq:graphbound}
tends to zero for every graph with $c<h$. On the other hand
by \eqref{eq:Ilimit} and \eqref{eq:L1variance},
$S_z^{\,\rm var}/D$ tends to $F_\gamma(z)$ in probability.
Its fixed moments are uniformly bounded, including moments
above $h$, by \eqref{eq:condupper} and \eqref{eq:Ilimit}.
Thus \eqref{eq:match} tends to $h! F_\gamma(z)^h$.
This proves Proposition~\ref{prop:matrices}.

%% file: laws.tex
\section{From the barrier to the limiting laws}\label{sec:laws}

We return to all three models. Except during the tail
estimate use $T=A\exp(\ell^{1/4})$.
All mean square estimates for errors in the modified law
are also upper bounds up to $1+o(1)$ in the original law,
by \eqref{eq:domination}.

\subsection{The square-weighted law}

Assume first $a_*\in\R$ and fix $x>0$. Let
\[
            \cL_x=\{U>\exp(xs)\}.
\]
Suppose $z<a_*+x$ is fixed and admissible. Then
\eqref{eq:coarseh} with $h=2$, transfer and Markov give
\begin{equation}\label{eq:below}
 \frac1D\E\ind_{\cL_x}|B_z|^2
  \ll \ell^{O(1)}
       \left(\e^{-xs}(1+\exp(m+zs)/A)\right)^{1/2}=o(1).
\end{equation}
By \eqref{eq:approx}, \eqref{eq:pieces} and the second
line of \eqref{eq:L2pieces}, the triangle inequality in
$L^2(\cL_x)$ gives
\[
                     \limsup\Pp_*(\cL_x)\le 1-F_\gamma(z).
\]
For $z>a_*+x$, the part of $\cL_x^c$ on $\cA_z$ has
square-weighted mass at most
\[
              \e^{xs}\Pp(\cA_z)
                    \ll \ell^{O(1)}T\exp(-m+(x-z)s)=o(1)
\]
by \eqref{eq:exception}. On $\cA_z^c$ the piece $B_z^-$ is
negligible in mean square by \eqref{eq:outside}. Thus
$\limsup\Pp_*(\cL_x^c)\le F_\gamma(z)$.
Sending $z$ to $a_*+x$ gives the limit of the tail.
If the threshold is at or below the left endpoint of the
support, the second bound with $z$ tending down to that
endpoint suffices. For $x<0$ we have
$\Pp_*(\log U\le xs)\le\e^{xs}$. This proves the claimed
law of $\log U/s$ including its possible atom at zero.
Subtracting $h_0/s$ gives \eqref{eq:biased}.

If $a_*=-\infty$ then $\gamma=+\infty$.
Use the threshold $\exp(m-\log A+xs)$ for $U$ with
any fixed real $x$. Its logarithm divided by $s$ tends to
$+\infty$. In \eqref{eq:below} the condition becomes
$z<x$, and the exceptional-set estimate above requires
$z>x$. They give the limit $V_\gamma$ for $Y$.
If $a_*=+\infty$ then \eqref{eq:below} holds for every
fixed admissible $z$ and every $x>0$. Let $z\to+\infty$.
The bound at $x<0$ is unchanged. This finishes the proof
of \eqref{eq:biased}.

\subsection{Both sides of the second moment}

We prove, with an absolute range $x\ge1$ and constants
depending on the fixed data, that
\begin{equation}\label{eq:tails}
           \Pp_*(|Y|>x)
                     \ll \exp(-c x^2)+\exp(-c x s).
\end{equation}
First the unmodified sum satisfies
$\E |B|^4\ll D^2\exp(C_7\ell)$.
By \eqref{eq:domination} and \eqref{eq:heighttransfer}
one may use the Steinhaus model. For any finite coefficients
$u_n$, Cauchy--Schwarz on the divisors of each product gives
\[
   \E_{\rm S}\left|\sum_n u_n X(n)\right|^4
        \le \left(\sum_n\tau(n)|u_n|^2\right)^2,
\]
where $\tau$ is the ordinary divisor function. Apply this
with $u_n=b(n)w(n/M)$, using the supremum of $w$ and
the support bound $n\le M L^{C_1}$ together with
$\sum_{n\le M^2}r(n)\tau(n)/n\ll L^{O(1)}$ by the Euler
product. For $x>C_4\sqrt\ell$, with $C_4$ sufficiently
large, Markov under $\Pp_*$ now gives the upper tail bound
$\exp(-xs/2)$, and the lower tail is at most
$\exp(h_0-xs)\le\exp(-xs/2)$. Here $h_0=O(\ell)$.

For $1\le x\le C_4\sqrt\ell$ take $T=A\exp(xs/8)$
and choose $C_2$ large enough to permit this throughout.
The error in \eqref{eq:approx} divided by $D$ is
$O(\exp(-c xs))$. For the upper tail use $z=x/2$.
The term involving $B_z^-$ is controlled by \eqref{eq:posz}.
The other term, by the calculation in \eqref{eq:below}
at level $\exp(h_0+xs)$, is at most
\[
        \ll\ell^{O(1)}
           \left(\e^{-h_0-xs}(1+\exp(m+xs/2)/A)\right)^{1/2}
                  \ll \exp(-c xs),
\]
since $m-\log A\le h_0$. This gives the upper half of
\eqref{eq:tails}.

For the lower tail, if $h_0\le 3xs/4$ use the direct
bound $\exp(h_0-xs)$. Otherwise take $z=-x/2$.
Now $m-\log A=h_0>3xs/4$, so \eqref{eq:negz} applies.
On the exceptional set the lower tail has mass at most
\[
         \ll \ell^{O(1)}T\exp(h_0-xs-m+xs/2)
                          =\ell^{O(1)}\exp(-3xs/8).
\]
Off this set use \eqref{eq:outside} together with
\eqref{eq:negz} and the approximation. This proves
\eqref{eq:tails}.

For every fixed real $v$, \eqref{eq:tails} gives uniform
integrability of $\exp(vY)$ under $\Pp_*$ as $M$ tends to
infinity, by taking $s$ sufficiently large. Since
$\E_*\exp(vY)=\exp(-v h_0/s)\E U^{1+v/s}$ for large $M$,
we obtain \eqref{eq:moments}. This proves
Theorem~\ref{th:law}.

\subsection{The least probability carrying a fixed mass}

For $\alpha<1-F$ put $x=F_\gamma^{-1}(1-\alpha)>a_*$.
For $x'$ sufficiently close to $x$ use the event
\[
           E(x')=\{U>\exp(m-\log A+x's)\}.
\]
It has ordinary probability at most $\exp(\log A-m-x's)$
and square-weighted probability tending to $1-F_\gamma(x')$.
If $x'<x$ this is eventually more than $\alpha$.
If $x'>x$, any set carrying mass $\alpha$ must obtain a
fixed positive amount from the complement of $E(x')$,
where $U$ is bounded by the threshold. This gives
$p_M(\alpha)\gg_{x'}\exp(\log A-m-x's)$. Letting $x'$
approach $x$ from both sides proves \eqref{eq:p}.

At $\alpha=1-F$ with $0<F<1$ the same lower bound with
$x'>a_*$ gives $\log p_M(\alpha)=o(s)$.
Take $x'$ just above $a_*$. The probability of $E(x')$
tends to zero and the shortfall in mass can be made less
than any fixed $\epsilon>0$. The complement has mass at
least $F/2$ for large $M$. Its top fraction
$2\epsilon/F$ by values of $U$, rounded up if necessary,
carries at least $\epsilon$ by averaging. This uses that
the largest atom of the original sampling space tends to
zero. Indeed the continuous models are nonatomic and the
pure character space has atoms of size $1/(q-1)$.
Sending $\epsilon$ to zero proves $p_M(\alpha)\to0$.

For $\alpha>1-F$, choose fixed admissible $z<a_*$ with
$1-F_\gamma(z)<\alpha$. By \eqref{eq:L2pieces},
\eqref{eq:domination} and \eqref{eq:approx}, any such
set must carry $\gg D$ of the mean square of $B_z$.
By \eqref{eq:sharpH}, transfer and \eqref{eq:domination},
$\E |B_z|^4\ll D^2$. Cauchy--Schwarz gives a positive
lower bound on the probability, as claimed.

\subsection{The ordinary law}

Suppose now that $\log\Hi/\log M\to+\infty$.
For fixed admissible $z<a_*$, all the fixed mixed moments
of $B_z/\sqrt D$ tend under the modified law to those of a
circular complex Gaussian of variance $F_\gamma(z)$, by
Proposition~\ref{prop:matrices} and \eqref{eq:L2pieces}.
By the method of moments applied to real projections,
this gives convergence in distribution, also under the
original law by total variation.

If $0<F<1$ take admissible $z<a_*<z'$.
By \eqref{eq:exception} and \eqref{eq:outside}, the part
$B^-_{z'}/\sqrt D$ tends to zero in probability,
while the limsup of $\E|B_z-B_{z'}|^2/D$ is at most
$F_\gamma(z')-F_\gamma(z)$. Thus \eqref{eq:approx} gives
\eqref{eq:CLT} on bringing the two levels together.
If $F=0$, use just $z'>a_*$ with $F_\gamma(z')$ as small
as desired. This argument for the zero limit uses only
\eqref{eq:height}. If $F=1$ take $z$ arbitrarily large
and bound $B_z^-$ in mean square by \eqref{eq:L2pieces}.

It remains to show \eqref{eq:expcurve} when $F>0$.
Under the ordinary law $U$ converges in distribution to
$F E_1$, where $E_1$ has exponential distribution of mean
one. For $0<p<1$ take $b_0=-F\log p$. Then
\begin{align*}
 \Pp(U>b_0)&\longrightarrow p,\\
 \E U\ind_{\{U>b_0\}}
   &=1-\E U\ind_{\{U\le b_0\}}\longrightarrow
                                   1-F+Fp(1-\log p).
\end{align*}
Only bounded truncations were used in the second line.
Every set of probability at most $\Pp(U>b_0)$ has mass
at most that of $\{U>b_0\}$, by comparison at the threshold.
Taking $p$ on either side of the solution of
\eqref{eq:expcurve} proves the assertion, since the
right hand side increases strictly from $1-F$ to one.
This finishes the proof of Theorem~\ref{th:mass}.

%% file: determinants.tex
\section{Nonzero determinants at the square-root length}\label{sec:det}

We turn to Theorem~\ref{th:full}. We first work in the range
\begin{equation}\label{eq:central}
                         q=M^{2+o(1)} ,
\end{equation}
on either side of the square-root length. Thus $s_Y\sim
s=\sqrt{2\ell}$. Here $b(n)=1$ and $\kappa=1$.
Use $K=1$ in \eqref{eq:y}. Take $w$ smooth as in
Theorem~\ref{th:full}, allowing each fixed derivative to cost
$L^{O(1)}$. Section~\ref{sec:central} will remove this extra
smoothness. For $\epsilon=\pm1$ denote by $\E_\epsilon^*$
the sum over characters of parity $\chi(-1)=\epsilon$,
excluding the principal character, divided by $(q-1)/2$.
Its total mass is $1+O(1/q)$.

The barrier $G_z(t)$ in \eqref{eq:barrier} is a real polynomial
on the small prime torus. Expand it in reduced positive
rationals $r$,
\begin{equation}\label{eq:maskr}
 G_z(t)=\sum_r d_r X(r)r^{-it},\qquad
 B_z^\circ=\sum_r d_r\sqrt r\,X(r)
                           \sum_n X(n)w(nr/M).
\end{equation}
Here $X(a/b')=X(a)\ov{X(b')}$ on units. Both integers
in each reduced $r$ have logarithm $O(\ell^9 d_0)=o(L)$,
and
\begin{equation}\label{eq:lone}
                          \sum_r |d_r|\le M^{o(1)} .
\end{equation}
Indeed, each cutoff on the segment has Chebyshev coefficients
bounded by two. The sum of the absolute monomial coefficients
of the Chebyshev polynomial of degree $b'$ is at most
$3^{b'}$ by its recurrence. Each substituted prime sum
costs $O(\sqrt y)$ in absolute coefficient sum, so the degree
bound gives \eqref{eq:lone}. These estimates are uniform
for $0<z\le C_3\sqrt{\ell}$.

\begin{prop}\label{prop:correction}
Under \eqref{eq:central} we have
\begin{equation}\label{eq:centralfourth}
 \E_\epsilon^* |B_z^\circ|^4
       =\E_{\rm S}|B_z^\circ|^4+
                   O\big(M^2(1+\ell^{O(1)}\exp(zs)/A)\big).
\end{equation}
\end{prop}

The absence of a power of $\ell$ on the first term inside
the error will be important when $\log A/s$ tends to a
positive number. We derive a formula for the correction
in this section and estimate its integral in
Section~\ref{sec:central}.

\subsection{A shifted determinant}

Fix $r_1,\ldots,r_4$ in the expansion, and define positive
integers $a,b'$ and positive real numbers $R,H$ by
\[
  \frac{r_1r_2}{r_3r_4}=\frac{a}{b'},\qquad (a,b')=1,\qquad
  R=(r_1r_2r_3r_4)^{1/2},\qquad H=\frac{\sqrt{ab'}}R\,\frac{M^2}q.
\]
Use the weight $w(x_1)w(x_2)\ov{w(x_3)w(x_4)}$ with
$x_i=n_i r_i/M$. Let $T_\delta(h)$ be the sum of these
weights over positive integers satisfying
\[
             a n_1 n_2-\delta b' n_3 n_4=hq ,
                      \qquad \delta\in\{+1,-1\}.
\]
In the fourth moment, parity orthogonality before removing
the principal character gives $R\sum_h(T_+(h)+\epsilon T_-(h))$
times the four coefficients. Only $T_+$ can have $h=0$,
and those terms together give the Steinhaus moment.

Extend $w$ by zero. The weighted density of
$x_1x_2-\delta x_3x_4$ in four continuous variables is
\begin{equation}\label{eq:Wdet}
 W_\delta(v)=\int_{(0,\infty)^3}
    w(x_1)w(x_2)\ov{w(x_3)w\left(\delta(x_1x_2-v)/x_3\right)}
                                     \frac{\dd x_1\dd x_2\dd x_3}{x_3}.
\end{equation}
The density of $(a n_1,b'n_3)=d$ for two independent
integers is
\[
      \rho_d=\sum_{j\ge1}\mu(j)\frac{(a,dj)(b',dj)}{(dj)^2}.
\]
Its sum over $d\ge1$ is one, by absolute convergence and
M\"obius inversion.

\begin{lem}\label{lem:det}
For $0<|h|\le M^{o(1)}$ we have
\begin{equation}\label{eq:det}
       R T_\delta(h)=\frac{M^2}{\sqrt{ab'}}W_\delta(h/H)
                  \sum_{d\mid |h|}d\rho_d+O(M^{3/2+o(1)}).
\end{equation}
Only $|h|\ll H=M^{o(1)}$ occur in the sum.
\end{lem}

\begin{proof}
Fix $n_1,n_3$ and put $d=(a n_1,b'n_3)$. Since
$a n_1,b'n_3<q$, we have $d\mid h$. Write
$A'=a n_1/d$, $B'=b'n_3/d$ and $k'=hq/d$. Then
$n_2\equiv k'\ov{A'}\bmod B'$ with the bar denoting inversion
here, and $n_4=\delta(A'n_2-k')/B'$. With
$e(x)=\exp(2\pi i x)$, Poisson summation on this progression
gives at frequency $j$ the phase $e(jk'\ov{A'}/B')$ times
\begin{equation}\label{eq:poissondet}
 \frac1{B'}\int_\R w(t r_2/M)
      \ov{w\left(\frac{\delta(A't-k')r_4}{B'M}\right)}
                                         e(-jt/B')\dd t.
\end{equation}
The weights for $n_1,n_3$ are still present.

For $j\ne0$, fix $d,n_3$. The integer $n_1$ runs over
multiples of $d/(a,d)$, with $(A',B')=1$. Thus $A'$ is
$a/(a,d)$ times a free integer coprime to $B'$, and
$a/(a,d)$ must itself be a unit. The supremum and total
variation of the weight as a function of the free integer
are $O_D(M^{o(1)}(1+|j|)^{-D})$ for each fixed $D$.
In fact differentiation once in that integer costs
$M^{-1+o(1)}$ before integration, and integration by parts
in $t$ gives the decay since $B'=M^{1+o(1)}$.
Completion and the Weil bound for Kloosterman sums
\cite[Corollary~11.12]{IK} bound partial sums of the phase by
\[
             \ll M^{o(1)}\sqrt{B'}\,(jk',B')^{1/2}
                           \ll M^{1/2+o(1)} |j|^{1/2}.
\]
The completion factor for the interval is
$O((1+M^{1+o(1)}/B')\log(2B'))$ and $q\nmid B'$.
Partial summation, followed by summation over $j\ne0,n_3,d$,
gives the stated error.

For $j=0$ replace the gcd condition by its density in the
integral over $n_1,n_3$. Indeed, expand by M\"obius inversion.
The divisibilities $dv\mid a n_1,b'n_3$ give a rectangular
lattice of steps $dv/(a,dv)$ and $dv/(b',dv)$.
For each $v$ the sum differs from the corresponding integral
divided by the lattice covolume by
\[
                   O\big(M^{o(1)}(1+M(a+b')/(dv))\big).
\]
This follows by one-dimensional summation in each variable,
as the mixed partial derivatives of orders $i,i'\in\{0,1\}$
are $O(M^{-i-i'+o(1)})$ from \eqref{eq:poissondet}.
Summing to a cutoff $M^{1+o(1)}$ bounding all possible
divisors and extending the absolutely convergent density
series costs $O(M^{1+o(1)})$. Finally the change of variables
to $x_1,x_2,x_3$ in the integral including the outside factor
$R$ gives $R M^2 d/(r_1r_2 b')=M^2d/\sqrt{ab'}$.
The fourth argument is $\delta(x_1x_2-h/H)/x_3$, giving
\eqref{eq:det}.
\end{proof}

\subsection{The principal character}

Put
\[
  I_\delta(u)=\int_0^\infty(W_\delta(x)+W_\delta(-x))x^{u-1}\dd x
                                     \qquad(\Re u>0).
\]
In particular $I_\delta(1)=|\int w|^4$. By Mellin inversion
the sum of the main terms of \eqref{eq:det} for $h\ne0$,
apart from $M^2/\sqrt{ab'}$, is
\begin{equation}\label{eq:mellindet}
   \frac1{2\pi i}\int_{(2)}H^u I_\delta(u)\zeta(u)
                        \left(\sum_{d\ge1}\rho_d d^{1-u}\right)\dd u .
\end{equation}
At $p$ let $e_p=v_p(ab')$. The local factor $G_{p,e_p}(u)$
of the parenthesis is the expectation of $p^{(1-u)j}$ when
$\Pp(j\ge i)=p^{-i-(i-e_p)_+}$ for $i\ge1$, by the gcd
condition at $p$ and $(a,b')=1$. Hence
\begin{equation}\label{eq:gcd}
  G_{p,0}(u)=\frac{1-p^{-2}}{1-p^{-1-u}},\qquad
  \frac{G_{p,e}(u)}{G_{p,0}(u)}
      =1+\frac{1-p^{-1+u}}{1+p^{-1}}\sum_{j=1}^e p^{-ju}.
\end{equation}
For the second identity subtract the tail law at $e-1$
from that at $e$. The difference starts at $i=e$ and the
remaining sum is geometric.

Shift the line to $\Re u=1/L$, crossing only the pole at
$u=1$ of $\zeta(u)$. This shift is justified by rapid
decay in vertical strips of $I_\delta$ for each smooth
weight, by integration by parts. The residue including
$M^2/\sqrt{ab'}$ is
\[
                      \frac{M^4}{qR}\left|\int w\right|^4 .
\]
The two signs multiply it by $1+\epsilon$. This removes
the principal character up to $O(M^{1+o(1)})$ since
$\sum_n w(nr_i/M)=(M/r_i)\int w+O(L^{O(1)})$ and replacing
$1/(q-1)$ by $1/q$ costs $M^{o(1)}$.

Define the exponential polynomial
\begin{align}
  K_z(u)&=\sum_{r_1,\ldots,r_4}
       d_{r_1}d_{r_2}\ov{d_{r_3}d_{r_4}}\,
         R^{-u}\prod_{p^e\Vert ab'} L_{p,e}(u),\label{eq:Kz}\\
  L_{p,e}(u)&=p^{-e(1-u)/2}
        \left(1+\frac{1-p^{-1+u}}{1+p^{-1}}
                              \sum_{j=1}^e p^{-ju}\right).\label{eq:localK}
\end{align}
Combining \eqref{eq:lone}, \eqref{eq:mellindet}
and \eqref{eq:gcd} gives
\begin{equation}\label{eq:correction}
 \begin{split}
 \E_\epsilon^* |B_z^\circ|^4
   &=\E_{\rm S}|B_z^\circ|^4+O(M^{3/2+o(1)})\\
   &\quad+\frac{M^2}{2\pi i\zeta(2)}\int_{(1/L)}
       (M^2/q)^u (I_+(u)+\epsilon I_-(u))
                         \zeta(u)\zeta(1+u)K_z(u)\dd u .
 \end{split}
\end{equation}

\subsection{Two opposite frequencies}

On the imaginary axis we have the exact identity
\begin{equation}\label{eq:opposite}
 K_z(it)=
 \frac{\E_{\rm S}
      |\cE(t/2)\cE(-t/2)G_z(t/2)G_z(-t/2)|^2}
        {\E_{\rm S}|\cE(t/2)\cE(-t/2)|^2}.
\end{equation}
Indeed, with $\theta=t\log p/2$ and $x=p^{-1}$, the Fourier
coefficient of index $\pm e$ of
\[
       |1-\sqrt x\,\e^{i(\phi+\theta)}|^{-2}
                         |1-\sqrt x\,\e^{i(\phi-\theta)}|^{-2}
\]
as a function of $\phi$, divided by its constant term,
equals $L_{p,e}(it)$. To check this set
$D_e=\sum_{j=0}^e \e^{i(e-2j)\theta}$ for $e\ge0$,
$D_{-1}=0$ and $D_{-2}=-1$. In the convolution of the two
geometric Fourier series split the sum
$\sum_{j\in\Z}x^{(|j|+|e-j|)/2}\e^{i(e-2j)\theta}$
at the endpoints of $[0,e]$. Dividing by the same sum for
$e=0$ gives
\[
                         \frac{x^{e/2}}{1+x}(D_e-xD_{e-2}),
\]
which equals \eqref{eq:localK}. In \eqref{eq:Kz} the factor
$R^{-it}$ puts the first two copies of $G_z$ at $t/2$ and
the two conjugate copies at $-t/2$. As the masks are real
on the torus this gives \eqref{eq:opposite}.

The right hand side is $O(1)$ for every $t$. The denominator
is at least one by the constant coefficient and the errors
outside the cubes are negligible. For $|t|\le1$ the
denominator divided by $\mass^2$ is comparable to
$(|t|+1/d_0)^{-2}$. Its logarithm after this division is
$2\sum_{p\le y}p^{-1}\cos(t\log p)+O(1)$. Up to
$\log p\le\min(d_0,1/|t|)$ replace the cosine by one at
bounded cost, and then use \eqref{eq:osc}. The numerator
divided by $\mass^2$ is
$\ll\ell^{O(1)}\exp(zs)/(|t|+1/d_0)$ by
\eqref{eq:jointbound} at two times. Hence
\begin{equation}\label{eq:Kbound}
 |K_z(1/L+it)|\ll
            \min\{1,\ell^{O(1)}\exp(zs)(|t|+1/d_0)\}.
\end{equation}
To see the passage from the imaginary axis, the frequencies
of $K_z(it)$ have size $O(\ell^9d_0)=o(L)$ by
\eqref{eq:Kz} and \eqref{eq:localK}. For a term
$\e^{it\lambda}$ the shift multiplies by $\exp(\lambda/L)$.
Extend the function $u\mapsto \e^u$ on $[-1/2,1/2]$
smoothly with compact support. Its rescaled multiplier is
convolution with a kernel bounded by $C_D L(1+L|t|)^{-D}$.
Convolving each of the two bounds separately proves
\eqref{eq:Kbound}, since $1/L\le1/d_0$.

%% file: central.tex
\section{The width of the weight in the determinant integral}\label{sec:central}

We show that the small frequencies in \eqref{eq:correction}
cost at most $\ell^{O(1)}\exp(zs)/A$ after dividing by $M^2$,
and all other frequencies cost $O(1)$. The proof uses
\eqref{eq:derivative} only here.

\subsection{Two Fourier estimates}

Let $f(v)=\int_0^\infty w(x)w(v/x)\dd x/x$ be the density
of the product of two variables with weight $w$. Write
$\mathcal F f(\lambda)=\int f(x)e(-\lambda x)\dd x$, with
$e(x)=\exp(2\pi i x)$ in this section. The Mellin transform
of $f$ is $W(t)^2$. By Plancherel, \eqref{eq:flat},
\eqref{eq:derivative} and the fixed compact support inside
$(0,\infty)$,
\begin{equation}\label{eq:f2}
       \|f\|_2^2\ll A^{-1},\qquad \|f'\|_2^2\ll A .
\end{equation}
For the derivative apply Plancherel to the derivative in
$\log v$ of $\sqrt v\,f(v)$. We also have
\begin{equation}\label{eq:fpoint}
  |\mathcal F f(\lambda)|
    =\left|\int w(x)\mathcal F w(\lambda x)\dd x\right|
                                  \ll \min(1,|\lambda|^{-1/2})
\end{equation}
by the $L^1$ bound on $w$ and by Cauchy--Schwarz.

Take $\sigma=1/L$ and $u=\sigma+it$. By the Fourier
transform of $|x|^{u-1}$ we have
\begin{align}
  I_\delta(u)&=C(u)J_\delta(t),&
  C(u)&=2(2\pi)^{-u}\Gamma(u)\cos(\pi u/2),\label{eq:riesz}\\
  J_\delta(t)&=\int_\R |\lambda|^{-u} P_\delta(\lambda)\dd\lambda,&
  P_\delta(\lambda)&=\mathcal F f(\lambda)
                            \ov{\mathcal F f(\delta\lambda)}.\nonumber
\end{align}
Indeed $P_\delta$ is the Fourier transform of
\eqref{eq:Wdet}. The power transform follows by inserting
$\exp(-\epsilon |x|)$ and using the gamma integral on
each half-line, then letting $\epsilon$ decrease to zero.
For fixed $0<\sigma<1$ the resulting factors are dominated
by a constant depending on $u$ times $|\lambda|^{-\sigma}$
away from zero, which is locally integrable at zero.
Stirling's formula gives
\begin{equation}\label{eq:Cfactor}
 |C(u)|\ll
   \begin{cases}
      1/|u|&(|t|\le1),\\
      |t|^{\sigma-1/2}&(|t|\ge1).
   \end{cases}
\end{equation}

The estimates we need are
\begin{equation}\label{eq:J}
       \sup_t |J_\delta(t)|\ll A^{-1},\qquad
       \int_{\R}(1+t^2/A^2)|J_\delta(t)|^2\dd t\ll A^{-1}.
\end{equation}
For the first bound split at $|\lambda|=1/A$.
On the inner part use \eqref{eq:fpoint}, on the other
use \eqref{eq:f2} and Plancherel, with $A^\sigma\ll1$.
For the second use Plancherel in $\log|\lambda|$ on each
half-line. The two estimates required are
\begin{align}
   \int |\lambda|^{1-2\sigma}|P_\delta(\lambda)|^2\dd\lambda
                          &\ll A^{-1},\label{eq:P1}\\
   \int |\lambda|^{3-2\sigma}|P'_\delta(\lambda)|^2\dd\lambda
                          &\ll A .\label{eq:P2}
\end{align}
For \eqref{eq:P1}, bound one squared factor using
$|\lambda|^{1-2\sigma}|\mathcal F f(\lambda)|^2\ll1$ from
\eqref{eq:fpoint}. For \eqref{eq:P2} do this with the
undifferentiated factor, then use
\[
        \int |\lambda|^2|(\mathcal F f)'(\lambda)|^2\dd\lambda
                  =\|(x f(x))'\|_2^2\ll A
\]
by \eqref{eq:f2}. The contribution from differentiating
the power in logarithmic coordinates is covered by
\eqref{eq:P1}. This proves \eqref{eq:J}.

\subsection{Estimating the integral}

On $|t|\le1$ use \eqref{eq:Kbound}, \eqref{eq:Cfactor}
and the supremum in \eqref{eq:J}. Since $(M^2/q)^\sigma$
is bounded, the contribution to \eqref{eq:correction}
after dividing by $M^2$ is at most
\[
        \ll\frac{\ell^{O(1)}\exp(zs)}{A}
                  \int_0^1\frac{t+1/d_0}{(t+1/L)^2}\dd t
             \ll\frac{\ell^{O(1)}\exp(zs)}A.
\]
We used $\log L+L/d_0\ll\ell^{O(1)}$.
On $|t|\ge1$ the functional equation of $\zeta$ gives
\[
       |C(u)\zeta(u)\zeta(1+u)|
                     \ll|\zeta(1-\sigma-it)\zeta(1+\sigma+it)|.
\]
For $\beta=1\pm\sigma$ and $R\ge2$,
\begin{equation}\label{eq:zeta4}
        \int_{1\le |t|\le R}|\zeta(\beta+it)|^4\dd t\ll R.
\end{equation}
For completeness take $M$ large enough that $\beta\ge0.99$.
Truncate $\zeta(\beta+it)^2$ at $R^8$ using
$\sum_{n\le x}\tau(n)=x\log x+(2\gamma_E-1)x+O(\sqrt x)$.
By partial summation, continuing the main term integrals
from $\Re u>1$, the error is bounded by
\[
       O\left(R(R^8)^{1/2-\beta}
                   +(R^8)^{1-\beta}\log(2R)/|t|\right)
\]
for $1\le |t|\le R$. Its mean square integral is $O(R)$.
The mean square integral of the finite sum is
\[
       \ll R+\left(\sum_{n\le R^8}\tau(n)n^{-\beta}\right)^2
            +\log(2R)\sum_{n\le R^8} n^{1-2\beta}\tau(n)^2
       \ll R .
\]
Indeed, in the expansion use the absolute bound for pairs
whose ratio lies outside $[1/2,2]$. For distinct comparable
indices, use $2ab\le a^2+b^2$ on the coefficients and sum
$1/|\log(m/n)|\ll n/|m-n|$ for each fixed $n$.
The last inequality follows by partial summation using
$\sum_{n\le x}\tau(n)^2\ll x\log^3(2x)$.
This proves \eqref{eq:zeta4}.

By dyadic summation and Cauchy--Schwarz,
\[
 \int_{|t|\ge1}\frac{|\zeta(1-\sigma-it)\zeta(1+\sigma+it)|^2}
                      {1+t^2/A^2}\dd t\ll A.
\]
Use the constant bound for $K_z$ in \eqref{eq:Kbound}
and the second estimate of \eqref{eq:J}. Another application
of Cauchy--Schwarz gives $O(1)$ for the remaining normalized
integral. This proves Proposition~\ref{prop:correction}.

\subsection{Using the correction}

Use the finite integral $\cI_T$ of
Section~\ref{sec:cutoffs}. Choose $T_1=L^{C_8}$ with $C_8$
a sufficiently large fixed constant. We have
\begin{align}
  \|B_z^\circ-\cI_{T_1}(G_z)\|_{4,{\rm S}}
                     &\ll \sqrt M L^{-10},\label{eq:compfour}\\
  \|B_z^\circ-\cI_T(G_z)\|_{2,{\rm S}}^2
       &\ll M\big((A/T)^\xi+L^{-10}\big)
                                \qquad(A\le T\le T_1).\label{eq:comptwo}
\end{align}
To see this, work first in the Steinhaus model. Mellin
inversion gives \eqref{eq:maskr} as the integral with no
frequency cutoff, the full $\cE(t)$ in place of $E(t)$,
and all rough $v\le M^2$ in place of $\cV(t)$, with the
factor $X(v)v^{-1/2-it}$. Indeed $r^{-it}$ changes the argument
of $w$ to $nr/M$ and leaves the factor $\sqrt r$ in
\eqref{eq:maskr}. On the support $n\ll M/r$ and the smooth
series converges absolutely for fixed $M$, justifying these
operations.

By the divisor bound in Section~\ref{sec:laws} the fourth
norm of the rough polynomial is at most $L^{O(1)}$, and
the part with a repeated prime has fourth norm
$\ll L^{O(1)}/\sqrt y$ by summing $\tau(v)/v$ over such $v$.
The fixed norms of the mask are bounded, and those of
$E-\cE$ are exponentially small in $\ell^2$ by
\eqref{eq:Euler}. Also $\int |W(t)|\dd t\ll L^{O(1)}$
by smoothness. Thus by independence of the two prime ranges
and H\"older we can restrict to squarefree $v$ and
$\Omega(u)\le\ell^2$ in the smooth series at negligible
fourth norm cost. After these restrictions the support
forces $|\log(v/M)|\ll1+\ell^9 d_0=o(R_0)$.
Inserting $\psi$ therefore makes no change in the full
integral. Finally $\int_{|t|>T_1/2}|W(t)|\dd t\ll L^{O(1)}/T_1$
by two integrations by parts. Taking $C_8$ sufficiently
large proves \eqref{eq:compfour}.
Compare the two finite integrals in mean square by
\eqref{eq:condupper}, replacing $\omega$ by the difference
of the cutoffs. The single-time bound
$\E_{\rm S}|E(t)G_z(t)|^2\ll\mass$ holds throughout the
range of $z$. Now \eqref{eq:flat} gives \eqref{eq:comptwo}.

In \eqref{eq:central} the second moments in
\eqref{eq:comptwo} transfer exactly to either parity with
the principal character included when even. In fact for
$a,b'$ positive and $<q/2$, parity orthogonality has no
terms with $a\equiv-b'\bmod q$, so the second moment proof
of Lemma~\ref{lem:transfer} applies since the two integers
to compare are $\le M^{1+o(1)}$. This includes the terms
of \eqref{eq:maskr}. The same observation applies to
\eqref{eq:mgf} with the orders used for \eqref{eq:exception}.
Removing the principal character preserves the upper bounds.
Its contribution to the original mean square is
$\ll M^2 L^{O(1)}/q=o(M)$, so $D\sim M$ under the
nonprincipal law of either parity.

To apply the proof of Section~\ref{sec:laws} at these lengths,
use $B_z^\circ$ in place of $B_z$ and keep $B_z^-$ unchanged.
By \eqref{eq:compfour}, Proposition~\ref{prop:matrices}
at $h=2$ for the Steinhaus moment, and
Proposition~\ref{prop:correction},
\begin{align}
       \E_\epsilon^* |B_z^\circ|^4/M^2
         &\ll \ell^{O(1)}(1+\Delta_z),\label{eq:centercoarse}\\
       \E_\epsilon^* |B_z^\circ|^4/M^2
         &\ll 1\qquad (0<z<a_*\ \text{fixed}).\label{eq:centersharp}
\end{align}
For the second bound $\ell^{O(1)}\Delta_z=o(1)$.
Only upper bounds in \eqref{eq:L2pieces} are needed for
\eqref{eq:biased} and the assertions on $p_M$. These bounds
hold by the preceding transfer and \eqref{eq:comptwo} for
$T/A\to\infty$. The exceptional estimates
\eqref{eq:exception} and \eqref{eq:outside} transfer as well.
Hence \eqref{eq:below} and the argument with $z$ above and
below the threshold prove \eqref{eq:biased}, and the proof
of the three assertions on $p_M$ goes through with
\eqref{eq:centersharp}. The additional condition for
\eqref{eq:CLT} is absent in this range.

For \eqref{eq:tails} an elementary third moment suffices for
large $x$. Under \eqref{eq:central} we have
\begin{equation}\label{eq:trivial3}
                 \|B/\sqrt M\|_3\ll L^{O(1)}
\end{equation}
for either nonprincipal family, for any of the stated
weights of bounded variation with norm and variation at
most a power of $L$. We prove this just below in
Lemma~\ref{lem:dualnorm}, independently of the central
argument. For $x>C_4\sqrt\ell$ take $C_4$ large enough and
use $\E_* U^{1/2}=\E U^{3/2}\ll L^{O(1)}$. For smaller
$x\ge1$ choose $T=A\exp(xs/8)$, with $C_8$ sufficiently
large in terms of $C_4$. The cost $L^{-10}$ in
\eqref{eq:comptwo} is $O(\exp(-cxs))$ throughout this
range. Equations \eqref{eq:centercoarse} and \eqref{eq:posz}
give the upper tail as before, and the negative tail costs
at most $\exp(-xs)$ because $h_0=0$.
This proves \eqref{eq:moments} in the central range for
smooth weights. Since $s_Y/s\to1$ and the tail bound gives
local uniformity in $v$, we can use $s_Y$ throughout.

\subsect{Removing the extra smoothness}
In logarithmic coordinates convolve $\e^{x/2}w(\e^x)$ with
a nonnegative smooth kernel of mass one and compact support
at scale $L^{-C_9}$. The resulting weight has $L^2$
distance $O(L^{-5})$ from $w$ if $C_9$ is sufficiently large,
by the supremum and variation bounds. Normalize it to
norm one. It satisfies \eqref{eq:flat} and
\eqref{eq:derivative} by the Fourier multiplier bound,
and \eqref{eq:decor} by the same convolution argument as in
the proof of \eqref{eq:Raverage}, since $L^{C_9}\ge A$.
Its support remains in a fixed compact subset of $(0,\infty)$
and its fixed derivatives are $L^{O(1)}$.
By orthogonality and the Riemann sum estimate with variation,
the change in $B/\sqrt M$ has second norm $O(L^{-5})$.
By \eqref{eq:trivial3} and interpolation its norm at
$2+2v/s$ is $o(1)$ for bounded $v$. Thus the moment formula
passes to $w$. The estimates on the mass of any event change
by $o(1)$ by Cauchy--Schwarz. Also, under the square-weighted
law, the event where the two sums differ by more than half
the modulus of the original sum has probability $o(1)$.
Elsewhere their logarithmic sizes differ by $O(1/s)$ after
scaling. This transfers the weighted law, and the proof for
$p_M$ applies by shifting any strict mass inequality by $o(1)$.
At the boundary use the weighted law and the averaging
argument in Section~\ref{sec:laws}.

%% file: completion.tex
\section{Completion and long sums}\label{sec:completion}

We finish Theorem~\ref{th:full} for the family of either
parity and then for their union. It suffices to work on
subsequences on which $\log q/\log M$ has a limit in
$[1,+\infty]$. If it is two we have just given the proof.
If it exceeds two, Theorems~\ref{th:law} and~\ref{th:mass}
apply at length $M=Y$ with a power margin in
\eqref{eq:height}. Parity can be fixed in this proof, since
the integers in the transfer of each required moment then
have size $<q/2$. When all fixed moments are used this
holds eventually at any fixed order by $\log q/\log M\to
\infty$. The principal character is negligible for the
original second moment and the moments in \eqref{eq:moments}
by its trivial bound $O(M L^{O(1)})$ and probability
$O(1/q)$. All the upper bounds for the truncated moments
hold on omitting it.

\subsection{The completed weight}

Suppose now $M\ge\sqrt q$, so $Y=q/M\to\infty$.
For prime $q$ and nonprincipal $\chi$ put
$\tau(\chi)=\sum_{j\bmod q}\chi(j)e(j/q)$, of modulus
$\sqrt q$. For $w$ supported in $[0,C]$, extended by zero
to negative arguments, let
\[
  F(v)=\int_0^\infty w(u)e(uv)\dd u,\qquad
  F_M(v)=\frac1M\sum_{n\ge1} w(n/M)e(vn/M).
\]
Using $\chi(n)=\sum_{j\bmod q}\ov{\chi(j)}e(jn/q)/
\tau(\ov\chi)$ gives
\begin{equation}\label{eq:complete}
 \frac{B}{\sqrt M}
    =\frac{\sqrt q}{\tau(\ov\chi)}
       \frac1{\sqrt Y}\sum_{1\le j<q/2}
             \ov{\chi(j)}\big(F_M(j/Y)+\epsilon F_M(-j/Y)\big).
\end{equation}
Write $B_0=1+\sup |w|+{\rm Var}(w)$, where the variation
includes endpoints. We have
\begin{equation}\label{eq:FM}
        F_M(v)\ll\frac{B_0}{1+|v|}\quad (|v|\le M/2),
       \qquad F_M(v)-F(v)\ll B_0(1+|v|)/M .
\end{equation}
The first bound follows by partial summation, the second
by the variation estimate for a Riemann sum. Also
$F(v),F'(v)\ll B_0/(1+|v|)$ by integration by parts.
The implied constants may depend on $C$.

\begin{lem}\label{lem:dualnorm}
In either nonprincipal parity family, for $Y=\min(M,q/M)$
tending to infinity and $w$ as above,
\begin{equation}\label{eq:L3}
             \|B/\sqrt M\|_3\ll B_0(\log(2Y))^{O(1)}.
\end{equation}
For $M\ge\sqrt q$ this bound also holds for any subsum of
the right hand polynomial in \eqref{eq:complete}, including
with $F$ in place of $F_M$.
\end{lem}

\begin{proof}
For coefficients bounded by $C'$ on positive integers
$\le 2J'$ the fourth moment of the associated character
sum is
\[
         \ll (C')^4 (J')^2(1+(J')^2/q)\log^3(2J')
                              \qquad (J'\ge1).
\]
Indeed, use all characters for an upper bound and apply
Cauchy--Schwarz to the at most $1+4(J')^2/q$ integers in
each product class, then
$\sum_{m\le x}\tau(m)^2\ll x\log^3(2x)$ from
$\tau(m)^2\le\tau_4(m)$. This proves \eqref{eq:L3} for
$M\le\sqrt q$ and treats the range $j\le Y$ in
\eqref{eq:complete}. On $J'<j\le 2J'$ with $J'\ge Y$,
truncated at $q/2$ if necessary, the second norm after
division by $\sqrt Y$ is $O(B_0\sqrt{Y/J'})$ by
orthogonality. By \eqref{eq:FM} the fourth power of the
fourth norm is
\[
             \ll B_0^4(Y/J')^2(1+(J')^2/q)\log^3(2J').
\]
As $Y\le\sqrt q$, interpolation bounds the third norm
by $O(B_0(Y/J')^{1/6}\log^{1/2}(2J'))$.
Dyadic summation proves the assertion.
\end{proof}

From now on in the long range suppose the limit of
$\log q/\log M$ is strictly less than two, so
$q\ge Y^{2+\delta}$ for some fixed $\delta>0$.
With $L_Y=\log Y$ put
\[
     g(u)=F(u)+\epsilon F(-u)\quad (u>0),\qquad
     g_0(u)=g(u)\ind_{[L_Y^{-D_0},L_Y^{D_0}]}(u)
\]
for a sufficiently large fixed $D_0$. Here $B_0\ll L_Y^{C_1}$
up to a fixed factor. We may replace
$F_M(j/Y)+\epsilon F_M(-j/Y)$ by $g_0(j/Y)$ in
\eqref{eq:complete} with second norm cost $O(L_Y^{-5})$.
Indeed the tails cost $O(B_0 L_Y^{-D_0/2})$ by
orthogonality and \eqref{eq:FM}, and the Riemann sum errors
on the retained range cost $O(B_0 L_Y^{3D_0/2}/M)$.
By Lemma~\ref{lem:dualnorm}, the cost in norm $2+2v/s_Y$
for bounded $v$ tends to zero as well.

\subsection{Preserving the Mellin amplitude}

For $u=1/2+it$, the Mellin transform of $g$ on the critical
line is
\begin{equation}\label{eq:gamma}
    \int_0^\infty g(x)x^u\frac{\dd x}x
       =(2\pi)^{-u}\Gamma(u)
          \big(\e^{i\pi u/2}+\epsilon\e^{-i\pi u/2}\big)W(-t).
\end{equation}
This follows by an exponential regularization as in
\eqref{eq:riesz}, since the support of $w$ stays inside a
fixed compact subinterval of $(0,\infty)$. The multiplier
of $W(-t)$ has modulus one at both parities by
$|\Gamma(1/2+it)|^2=\pi/\cosh(\pi t)$. Thus $\|g\|_2=1$.
After the truncation, $\|g_0\|_2=1+O(B_0 L_Y^{-D_0/2})$.
We apply the short sum result with the normalized weight
$g_0/\|g_0\|_2$ and length $Y$.

Here are the details of the weight hypotheses. Its support,
supremum and variation meet the stated bounds with a larger
fixed exponent, by \eqref{eq:FM} and the bounds on $F,F'$.
Before normalization the change of Mellin transform from
\eqref{eq:gamma} in supremum and second norm is
$O(B_0 L_Y^{-D_0/2})$, by the integral and by Plancherel,
respectively. This preserves the supremum bound in
\eqref{eq:flat} and \eqref{eq:decor}, the latter by
Cauchy--Schwarz for $|v|\le2D_0\log L_Y$. Outside this range
the new correlation is zero by support.

For the tail in \eqref{eq:flat}, the same comparison gives
$O((A/T)^\xi+B_0^2 L_Y^{-D_0})$. In addition it is
$O(B_0^2 T^{-1/2})$ for all $T\ge1$. To see this second
bound, use Plancherel on $x>\sqrt T$ and integrate by parts
on $x\le\sqrt T$ in the logarithmic coordinate. The variation
of $\sqrt{x}\,g_0(x)$ on the latter interval is
$O(B_0 T^{1/4})$ by the bounds on $F,F'$.
Use the first comparison for $T\le L_Y^{8(C_1+2)}$ and the
second for larger $T$. For instance, $D_0>10(C_0+C_1+3)$ suffices for the
comparisons above, giving \eqref{eq:flat} with exponent
$\min(\xi,1/4)$.
The extra derivative hypothesis \eqref{eq:derivative} was
only needed for the central length.

Consequently the weighted law, the moments near two and
the conclusions on $p_M$ apply by \eqref{eq:complete} and
the same approximation argument as at the end of
Section~\ref{sec:central}. In particular $D\sim M$.
The factor $\sqrt q/\tau(\ov\chi)$ has modulus one.

\subsect{Keeping the argument of the sum}
For the complex limit in \eqref{eq:CLT} suppose
$\log q/\log Y\to\infty$ in this long range. We explain
why multiplication by $\sqrt q/\tau(\ov\chi)$ does not change
the convergence for the part below the barrier. For each
fixed nonzero integer $j$ and each $a$ coprime to $q$ we have
\begin{equation}\label{eq:gauss}
   \left|\E_\epsilon^* \chi(a)
              \left(\frac{\sqrt q}{\tau(\ov\chi)}\right)^j\right|
                                  \ll_j q^{-1/2}.
\end{equation}
For $j>0$ the power inside can be written
$(\epsilon\tau(\chi)/\sqrt q)^j$. Expand the Gauss sums and
use parity orthogonality. This leaves two hyper-Kloosterman
sums
\[
      \sum_{\substack{x_1,\ldots,x_j\bmod q\\
                      x_1\cdots x_j\equiv \pm\ov a\bmod q}}
                                  e((x_1+\cdots+x_j)/q)
\]
times $q^{-j/2}$ and unit factors, with a negligible correction
for the principal character. Their absolute values are at
most $j q^{(j-1)/2}$ by Deligne's bound. Indeed, take all
characters trivial and all exponents one in
\cite[Theorem~4.1.1]{KatzG}. The sheaf has rank $j$ and weight
$j-1$, and the prescribed product is nonzero.
For $j=1$ the sums have one term. Conjugation gives the
negative powers.

At length $Y$ the sum of the absolute coefficients of the
finite polynomial $B_z$ in the phases and their conjugates
is at most $Y^{O(1)}$. This follows from \eqref{eq:lone},
the ranges of the two integer variables and the finite
integral of length $L_Y^{O(1)}$. Each fixed mixed moment
with unequal exponents after multiplication by the Gauss
factor is therefore $O(q^{-1/2}Y^{O(1)})=o(1)$ by
\eqref{eq:gauss}. Equal exponents are unchanged, and the
principal character can be removed at cost $q^{-1}Y^{O(1)}$.
The same method of moments and approximation in probability
as in Section~\ref{sec:laws} proves \eqref{eq:CLT}.
The argument for \eqref{eq:expcurve} uses only the modulus.

All distributional assertions pass from either parity to
their union since the limits agree and $D\sim M$ in both.
For the three assertions on least probabilities the same
threshold proof applies to the union. In particular any
event of probability tending to zero carries at most
$1-F+o(1)$ of the mass in either family, hence in the union.
This finishes the proof of Theorem~\ref{th:full}.

\subsection{The initial interval}

For fixed $0<c<1$ apply Theorem~\ref{th:full} to
$w=\ind_{(c,1]}/\sqrt{1-c}$, with $A=1$. The sum up to $cM$
has second norm $O(\sqrt{cM})$ for large $M$ by orthogonality.
Thus the square-weighted law passes to the initial interval
on letting $c$ decrease to zero, by the event comparison at
the end of Section~\ref{sec:central}. The original mean square
is $\sim M$ by orthogonality including the principal character
and then removing its $O(M^2/q)$ contribution.

For the moments, take $c$ dyadic and split the discarded
part into dyadic intervals $(M'/2,M']$ with $M'=2^{-j}M$.
Put $Y'=\min(M',q/M')$. For $2^j\le\sqrt Y$ we have
$\sqrt Y\le Y'\le Y^{3/2}$. The norms at exponent
$2+2v/s_Y$ divided by $\sqrt{M'}$ are uniformly bounded
by the result on fixed relative intervals, since
$v s_{Y'}/s_Y$ stays bounded. The local uniformity follows
from \eqref{eq:tails} and the norm approximations above.
For $2^j>\sqrt Y$ Lemma~\ref{lem:dualnorm} gives at most
a fixed power of $\log(2Y)+j$ since $Y'\le2^j Y$.
The same elementary bound holds if $M'$ stays bounded.
After scaling by $\sqrt M$ each contribution has the
additional factor $2^{-j/2}$. Summing by the triangle
inequality, then letting $c$ tend to zero, proves
\eqref{eq:openingmom}. Finally the threshold argument
giving \eqref{eq:p} proves \eqref{eq:opening} for this
interval as well. This completes Theorem~\ref{th:opening}.

%% file: quotients.tex
\section{A test for signs on polynomial values}\label{sec:quotients}

Let $P\in\Z[X]$ have degree $d_P\ge1$, positive leading
coefficient and no repeated factor over $\Q$. Write $k$ for
its number of irreducible factors over $\Q$. Let
$g(n)=\lambda(n)=(-1)^{\Omega(n)}$ or
$g(n)=\mu(n)=\lambda(n)\ind_{n\ {\rm squarefree}}$.
We give a necessary consequence of failure of
\begin{equation}\label{eq:chowla}
                         \sum_{n\le x}g(P(n))=o(x),
\end{equation}
ignoring finitely many nonpositive arguments.
The consequence tests a difference between one prime and two
primes, averaged over several scales and grouped just by
the size of the remaining quotient. The sums in the test
contain neither of the signs in \eqref{eq:chowla}.

The use of the small cofactor theorem, the difference of
prime weights and the sieve bound below are shared with
the companion manuscript \cite{Multiplicities}, where the
test uses short quotient intervals and an average over
moduli. Here the insertion scales are combined, a single
phase is prescribed and the conclusion holds for every
prime modulus in a higher range. We include the reduction to
make the dependence on the small cofactor theorem explicit.

\subsection{Data for the test}

Define
\begin{equation}\label{eq:roots}
   \rho(s)=\#\{u\bmod s:P(u)\equiv0\bmod s\},\qquad
   R(s)=\prod_{p\mid s}\sup_{i\ge1}\rho(p^i).
\end{equation}
Thus $R(1)=1$. We have $\rho(s)\le R(s)$,
$R(sv)\le R(s)R(v)$ and $R(p)\ll_P1$.
Indeed take $A_0,B_0\in\Z[X]$ with $A_0P+B_0P'=c\ne0$
a constant. For $a=v_p(c)$ and $i>2a$ a root modulo
$p^i$ has derivative of valuation at most $a$, so it agrees
modulo $p^{i-a}$ with a $p$-adic root by Hensel's lemma.
This gives $\rho(p^i)\le d_P p^a$. At $p\nmid c$ roots lift
uniquely. The multiplicative bounds follow by the Chinese
remainder theorem, since every nonzero $R(p)$ is at least one.

Outside a fixed finite set $R(p)=\rho(p)$ is the sum of the
numbers of degree one prime ideals over $p$ in the $k$ fields
generated by a root of each factor, counted separately.
For a root $\theta$ of a factor with leading coefficient $a$,
use the integral generator $a\theta$ in Dedekind's theorem
\cite[Theorem~1]{Conrad}, excluding primes dividing the
indices, leading coefficients, discriminants and pairwise
resultants \cite{Neu}.
The prime ideal theorem for fixed fields gives
\begin{equation}\label{eq:rootprime}
        \sum_{p\le x}R(p)\log p
               =kx+O_P(x\exp(-c_P\sqrt{\log x})).
\end{equation}
Prime powers and prime ideals of higher residue degree are
absorbed in this error. For the fixed-field estimate see
\cite{LagariasOdlyzko} and \cite[Theorem~1.1]{HulseMurty}.
A possible exceptional zero for a fixed field is absorbed
by reducing $c_P$. In particular $b(n)=g(n)\sqrt{R(n)}$
satisfies \eqref{eq:primes} with $\kappa=k$.

\subsect{Large prime factors}
Fix $0<\eta<1/10$ and
$0<a<\alpha<\min(\eta/5,1/(20d_P))$. Put $L_N=\log N$.
For a positive integer $r_0$ and some fixed $\sigma>0$
consider the factorizations
\begin{equation}\label{eq:lines}
 \begin{gathered}
  N<n\le2N,\qquad P(n)=d m',\qquad
  d=p_1\cdots p_{r_0},\\
   p_1\ge\cdots\ge p_{r_0}>N^\sigma,\qquad
                        p_{r_0}^{\,a}<m'<p_{r_0}^{\,\alpha}.
 \end{gathered}
\end{equation}
All $p_i$ are primes. Require strict inequalities between
successive primes for the M\"obius question. There is at most
one list for each $n$, since these are the largest prime
factors of $P(n)$, counted with multiplicity.

\subsect{The small insertion}
Fix nonnegative smooth densities $f_1,f_2$ of integral one
compactly supported in $(1.05,1.15)$ and $(1.30,1.40)$,
respectively. For $f=f_1,f_2,f_1*f_2$, with additive
convolution, put masses on primes proportional to
\[
           \frac{\rho(p)\log p}{p U_0} f(\log p/U_0)
\]
and denote the resulting probability law by $\pi_{f,U_0}$.
By \eqref{eq:rootprime} each normalizing sum tends to $k$ as
$U_0\to\infty$. Let
\begin{equation}\label{eq:insertion}
       \epsilon_{U_0}=\pi_{f_1*f_2,U_0}
           -\Law(p p'),\qquad
       a_{U_0}(v)=v\epsilon_{U_0}(v)/\rho(v)
\end{equation}
on the support, with $p,p'$ independent of laws
$\pi_{f_1,U_0},\pi_{f_2,U_0}$ respectively. Put the coefficient
equal to zero elsewhere. The supports of the two laws in
the difference are disjoint, $a_{U_0}(v)\ll1$ and
$\exp(2.35 U_0)<v<\exp(2.55 U_0)$ there.
The convolution in \eqref{eq:insertion} makes the limiting
distributions of $\log v/U_0$ under the two laws identical.

Use the set of insertion scales
\begin{equation}\label{eq:Uset}
     \cS_N=\{10^j:j\in\N,\ (\log L_N)^2\le10^j\le\sqrt{L_N}\}.
\end{equation}
For $v\mid m'$ put $s'=m'/v$. Group by this quotient, using
\begin{equation}\label{eq:ts}
  t_{s'}=\frac1{|\cS_N|}\sum_{U_0\in\cS_N}
         \sum_{\substack{\eqref{eq:lines},\ v\mid m'\\m'/v=s'}}
                         a_{U_0}(v),\qquad
  A_{s'}=\frac{t_{s'}}{\sqrt{R(s')}} ,
\end{equation}
with $A_{s'}=0$ if $R(s')=0$. On a dyadic interval
$M/2<s'\le M$ meeting the support we have
\begin{equation}\label{eq:Msize}
          N^{a\sigma/2}<M<N^{1/10}
\end{equation}
for large $N$, since $v=N^{o(1)}$ and $p_{r_0}\ll_P N^{d_P}$.
Set
\begin{equation}\label{eq:modulation}
   X_0=N/L_N,\qquad V=M(\log M)^{k-1},\qquad
   a_M=(\log M)^{k-1}\exp((\log\log M)^{2/3}).
\end{equation}

\begin{thm}\label{th:poly}
If \eqref{eq:chowla} fails, there is a sequence $N\to\infty$
along which the following holds for every sufficiently large
fixed $r_0$. One can choose $\sigma>0$ and $c_0>0$ such that
for at least $c_0 L_N$ values of $M$ which are powers of two
and satisfy \eqref{eq:Msize}, the sum
\begin{equation}\label{eq:T}
    \cT_a(X)=\sum_{M/2<s'\le M} A_{s'} X(s')\e^{ia s'/M}
\end{equation}
satisfies
\begin{equation}\label{eq:many}
 \Pp\left(\left|\cT_{a_M}(X)\right|
                           \ge c_0 X_0/\sqrt V\right)\ge c_0 .
\end{equation}
This holds simultaneously for each of the following laws.
\begin{itemize}
\item Choose a uniform character modulo any prime
$M^{2+1/\ell}\le q\le 2M^3$, with $\ell=\log\log M$.
\item Take $\theta$ uniform on any interval of length $H\ge1$
and $X(n)=\chi(n)n^{i\theta}$, with $\chi$ an independent
uniform character modulo a prime $M^\eta\le q\le2M^3$, or
$q=1$ and $\chi=1$, provided $qH\ge M^{2+1/\ell}$.
\end{itemize}
For $q>1$ one may require $\chi$ to be nonprincipal within
the event. Without the phase, $\cT_0$ satisfies the same
size conclusion on a proportion at least
$\exp(-(k-1)\ell-C\sqrt\ell)$, for some constant $C$.
Even without a bias, the root mean square of $\cT_a$ is
$O(X_0/\sqrt V)$ on each such interval and for every $a$.
\end{thm}

For $q>1$ one has $v<q^\eta$ and $q<p_{r_0}^\eta$ on
the terms in question, since $M<2m'<2p_{r_0}^\alpha$.
In particular the multiplicative phase separates as
\[
       X(s')=X(P(n))\ov{X(v)}
                              \prod_{i=1}^{r_0}\ov{X(p_i)}.
\]
The remaining phase in \eqref{eq:T} is an explicit function
of $s'/M$. For $P(n)=n^2+1$ it has fewer than
$(\log M)^\epsilon$ oscillations for every fixed $\epsilon>0$
and sufficiently large $M$.

\subsection{Proof of Theorem~\ref{th:poly}}

\subsect{Keeping the bias}
If \eqref{eq:chowla} fails, by dyadic summation we can suppose
along a sequence that $N^{-1}\sum_{N<n\le2N}g(P(n))\to\beta\ne0$.
Let $S^0_{r_0}$ be the sum of $g(m')$ over \eqref{eq:lines}
without the lower bound on $p_{r_0}$. Take a subsequence
on which $(-1)^{r_0} S^0_{r_0}/N\to\beta_{r_0}$ for every
fixed $r_0$. The small cofactor theorem
\cite[Theorem~1.1]{Cofactor}, with
$w_*=\alpha^k-a^k$ and $c_k=\exp(-k\gamma_E)/k!$, gives
for every finite set $\cR$ of ranks with $w_*|\cR|\ge1$
\[
        \left|\beta-\frac{1}{c_k w_*|\cR|}
                     \sum_{r_0\in\cR}\beta_{r_0}\right|
                         \ll_P (w_*|\cR|)^{-1/2}.
\]
This is the limiting estimate, with a constant independent
of the finite set. Thus $\beta_{r_0}\to c_k w_*\beta$,
since otherwise there are arbitrarily large finite sets
of ranks with errors bounded away from zero of one sign.

Fix a sufficiently large $r_0$. The number of primes in
$(N^\sigma,N^{1/4}]$ dividing $P(n)$ has mean tending to
$k\log(1/(4\sigma))$ and variance at most the mean plus
$o(1)$ for fixed $0<\sigma<1/4$. Indeed
\eqref{eq:rootprime} gives the mean by partial summation,
and counting roots for pairs of distinct primes by the
Chinese remainder theorem gives the second moment, with
total counting error $O_P(N^{-1/2})$. By Chebyshev,
choosing $\sigma$ small enough makes the proportion with
fewer than $r_0$ such primes arbitrarily small. We can
therefore restore the lower bound on $p_{r_0}$ and obtain
\begin{equation}\label{eq:bias}
                         \left|\sum_{\eqref{eq:lines}}g(m')\right|
                                                      \gg N .
\end{equation}

\subsect{Several scales at once}
Write $Z_{U_0}(n)=\sum_{v\mid P(n)}|a_{U_0}(v)|$.
For uniform $n$ in the dyadic interval,
\begin{equation}\label{eq:scales2}
   \E_n\left|\frac1{|\cS_N|}
                   \sum_{U_0\in\cS_N}(Z_{U_0}(n)-2)\right|^2
                                    \ll \frac1{|\cS_N|}+N^{-1/2}.
\end{equation}
Indeed divisibility by $v$ has density
$\rho(v)/v+O(\rho(v)/N)$. By \eqref{eq:insertion} the main
term for the mean is exactly two. Two distinct scales use
disjoint prime ranges and hence give main term four for
the mean of the product. At a single scale the second
moment is bounded, since after expansion at most four
distinct primes occur and
\[
           \sum_{\exp U_0<p<\exp(3U_0)}\rho(p)/p\ll 1
\]
by \eqref{eq:rootprime}. All counting errors per pair of
scales are $N^{-1+o(1)}$, as the individual inserted factors
are at most $\exp(3\sqrt{L_N})$.

The inserted primes are all below $N^\sigma$. Thus on
\eqref{eq:lines} we have $v\mid P(n)$ if and only if
$v\mid m'$ for the insertions. For Liouville,
$a_{U_0}(v)g(m'/v)=-|a_{U_0}(v)|g(m')$ on these terms.
For M\"obius this still holds unless a prime of $v$ has
square dividing $P(n)$. The number of such exceptional $n$
over all scales is at most
\[
   \ll_P \sum_{\exp((\log L_N)^2)<p<\exp(3\sqrt{L_N})}
                   (1+N/p^2)=o(N/L_N^2).
\]
There are $O_P(L_N^2)$ possible $v$ per $n$ in each scale.
Using Cauchy--Schwarz in \eqref{eq:scales2}, the uniqueness
in \eqref{eq:lines} and $|\cS_N|\to\infty$ gives
\begin{equation}\label{eq:globalbias}
       \sum_{s'} t_{s'} g(s')
                = -2\sum_{\eqref{eq:lines}}g(m')+o(N).
\end{equation}

\subsect{An upper bound on one quotient}
Set
\[
       \Sigma(s')=\prod_{\substack{p\mid s'\\p>2d_P,\ p\nmid c}}
                                     (1-\rho(p)/p)^{-1},
\]
with $c$ the constant in the proof of the bound on $R(p)$.
We claim that even with absolute values inside
\eqref{eq:ts}, for $M/2<s'\le M$,
\begin{equation}\label{eq:onequo}
                 |t_{s'}|\ll (X_0/V) R(s')\Sigma(s').
\end{equation}
For fixed $v,s'$ arising in the sum we have $s'v=m'\ll_P
N^{1/20}$. In each root class modulo $s'v$ the variable $n$
runs over a progression of length $\asymp N/(s'v)$.
For every prime $p\le N^\delta$, $\delta<\sigma$, with
$p>2d_P$ and $p\nmid c s'v$, this progression must avoid
the $\rho(p)$ roots of $P$, since $P(n)/(s'v)=d$ has
no prime factor that small. The Selberg upper bound sieve
\cite[pp.~153--167]{IK} gives for each progression
\[
  \ll\frac{N}{s'v}
        \prod_{p\le N^\delta}^{\prime}(1-\rho(p)/p)
                  +N^{1/4+o(1)}
       \ll \frac{N\Sigma(s'v)}{s'v L_N^k},
\]
where the prime on the product indicates the exclusions.
For detail, use Selberg weights on squarefree divisors up to
$N^{1/8}$. In the unrestricted squarefree sum with local
weights $\rho(p)/(p-\rho(p))$, the mean log divisor after
normalization is at most $k\delta L_N+O_P(1)$ by
\eqref{eq:rootprime}. Thus cutting at $N^{1/8}$ keeps at
least half the sum if $\delta$ is sufficiently small.
For each pair of sieve divisors $b_1,b_2$ the discrepancy
of the root count modulo $[b_1,b_2]$ is bounded by
$d_P^{\omega([b_1,b_2])}$, with $\omega$ counting distinct
prime factors here. The Selberg coefficients are bounded
by $N^{o(1)}$, as follows also from the product of the
reciprocals $(1-\rho(p)/p)^{-1}$. This gives the stated
error. The last bound uses \eqref{eq:rootprime} and the
length of the progression.

For each insertion we have $\rho(s'v)\le R(s')\rho(v)$
by unique lifting at its primes, and
$\Sigma(s'v)\ll\Sigma(s')$. Now
$\sum_v\rho(v)|a_{U_0}(v)|/v=2$ at each scale. Summing
over the root classes and insertions and then averaging
proves \eqref{eq:onequo} by \eqref{eq:Msize}.

The weights $R(s')\Sigma(s')^j$ for $j=0,1,2$ satisfy the
hypothesis on $r$ in \eqref{eq:primes}, since their prime
values differ from $R(p)$ by $O_P(1/p)$.
By Corollary~\ref{cor:D} and \eqref{eq:onequo} we obtain
on each quotient interval
\begin{equation}\label{eq:twonorms}
       \sum |t_{s'}|\ll X_0,\qquad
             \sum |A_{s'}|^2\ll X_0^2/V .
\end{equation}
There are $O(L_N)$ intervals. Thus \eqref{eq:bias} and
\eqref{eq:globalbias} give $\gg L_N$ such intervals with
\begin{equation}\label{eq:localbias}
             \left|\sum_{M/2<s'\le M} t_{s'} g(s')\right|\gg X_0.
\end{equation}

\subsect{Using the mass of the dual sum}
On one of the intervals in \eqref{eq:localbias} take
$b(s')=g(s')\sqrt{R(s')}$ and
$w(u)=\sqrt2\,\ind_{(1/2,1]}(u)\e^{iau}$. Then
$D\asymp V$. For both arithmetic laws, uniformly in $a$,
\begin{equation}\label{eq:inner}
   \E|\cT_a|^2\ll X_0^2/V,\qquad
                         |\E \cT_a\ov B|\gg X_0 .
\end{equation}
The first bound follows from \eqref{eq:twonorms} and
orthogonality, with the off-diagonal estimate of
Section~\ref{sec:cutoffs} for a time interval. The same
estimate by polarization bounds the off-diagonal terms of the
mixed mean by $O(X_0 M\log(2M)/(qH))$ when time is averaged.
For $q>1$, terms with $q\mid s'$ omitted from the diagonal
of the mixed mean cost $o(X_0)$ by \eqref{eq:twonorms}
and the bound $\sum_{q\mid s',\,s'\le M} R(s')\ll
M L^{O(1)}/q$ from the Euler product. The phases cancel
on the diagonal, so \eqref{eq:localbias} proves the
second assertion. The principal character for $q>1$
accounts for $o(D)$ of the mean square of $B$.
For pure characters use Cauchy--Schwarz and $M/q=o(1)$.
For time averaging, its contribution divided by $D$ is
$O(1/q+M\log(2M)/(qH))$ by the same off-diagonal estimate
without a congruence.

Where $|\cT_a|\le c_1 X_0/\sqrt V$ the absolute contribution
to the mixed mean is $O(c_1 X_0)$ by Cauchy--Schwarz.
With $c_1$ small, the remaining nonprincipal event
(or the entire remaining event if $q=1$) must therefore
carry a fixed positive fraction of $D$ by \eqref{eq:inner}.
For $a=a_M$ we have $a_*=+\infty$ in \eqref{eq:limits}.
Theorem~\ref{th:mass} now proves \eqref{eq:many}.
For $a=0$ we have $F=0$, both when $k=1$ and when $k>1$,
and \eqref{eq:p} gives the stated lower bound. This proves
Theorem~\ref{th:poly}.

\subsect{What is left to prove}
For example, one could rule out a bias by finding, for
each fixed rank and margin, on all but $o(L_N)$ quotient
intervals, one permitted prime modulus per interval where
the proportion in \eqref{eq:many} tends to zero for every
fixed positive multiple of $X_0/\sqrt V$. The proof above
controls the mass of the dual multiplicative sum $B$.
Cancellation in the coefficients $t_{s'}$ after the one-prime
and two-prime insertions is still needed for such an argument.
Theorem~\ref{th:poly} leaves \eqref{eq:chowla} open in
general.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches and
internal checks. These are proposed proofs. No part is
claimed to have been verified and understood by a human.

The accompanying \texttt{carriers\_checks.js} compares the
local gcd series, its Laurent expression and a circle integral.
It checks the two-frequency identity for a mask at two primes,
the parity decomposition of the fourth moment, the Gauss
factor in completion and its powers through six. It also
checks all bipartite graphs with equal parts of size at most
four, the matrix encoding on finite sets of integers, and
the signs in the insertion step. The tests concern finite
identities and do not establish the analytic estimates.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup